\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{magblue}{HTML}{006BA4}
\definecolor{magfill}{HTML}{DCEBF5}
\definecolor{verm}{HTML}{C84B00}
\definecolor{vermfill}{HTML}{FDECE0}
\definecolor{violink}{HTML}{5B3A82}
\definecolor{violfill}{HTML}{EEE7F5}
\definecolor{midgray}{HTML}{6E757C}
\definecolor{softgray}{HTML}{F1F2F4}

\newcommand{\papertitle}{Gaussian Winding Bridges on Poisson--Dirichlet Cycles\\[0.14em]
  in the Three-Dimensional Spin-\(1/2\) Heisenberg Ferromagnet}
\newcommand{\pdfpapertitle}{Gaussian Winding Bridges on Poisson\textendash Dirichlet Cycles in the Three-Dimensional Spin-1/2 Heisenberg Ferromagnet}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{January 5, 2027}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Poisson-Dirichlet PD(2) cycle lengths, conditionally Gaussian winding bridges, exact integer-length local limits, all-cycle winding energy, lattice differences, and scaled-field spin-winding laws in the three-dimensional spin-1/2 Heisenberg ferromagnet},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.16\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.12\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.14}
\newtheoremstyle{pdthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{pdrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{pdthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{pdrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.30\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{7.5mm}%
    \setlength{\rightmargin}{7.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.03}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.18\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\tx}{t_{\mathrm x}}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\Large\papertitle\par}
  \vspace{0.32\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
We determine the joint scaling laws of macroscopic exchange cycles, spatial
windings, and spin magnetization in the low-temperature phase of the
three-dimensional spin-\(1/2\) Heisenberg ferromagnet
\(H_L = -t_{\mathrm{x}} \sum_{\langle i,j\rangle} P_{ij}\) (where \(P_{ij}\)
exchanges spins at neighboring sites and each undirected bond is counted once)
on periodic simple cubic tori
\(\Lambda_L = (\mathbb{Z}/L\mathbb{Z})^3\) of even side length
\(L = 2(n+2) \ge 4\) (\(V = L^3\)) in T\'oth's two-color random-interchange
representation. At any sufficiently large fixed exchange time
\(s = \beta t_{\mathrm{x}}\) (\(\beta, t_{\mathrm{x}} > 0\)), let
\(\mathbb{P}\) and \(\mathbb{E}_0\) denote the zero-field two-color law and
expectation, let \(\rho = 2m(s) \in (0, 1]\) be the macroscopic cycle density
set by the spontaneous magnetization \(m(s) > 0\), let
\(w_C = W_C/\sqrt{\beta L}\) be the rescaled signed axis-\(0\) winding of
cycle \(C\), and let
\(K = \tfrac{3}{2}\lim_{L\to\infty}\mathbb{E}_0[\sum_C w_C^2] > 0\) be the
spin stiffness. When cycles are ranked by nonincreasing length and both
sequences are padded with zeros, the ranked length fractions and matching
windings converge jointly in distribution in \(\ell^2 \times \ell^2\) (for
continuous tests of exponential winding growth) to \((\rho P, W)\), where
\(P \sim \mathrm{PD}(2)\) and, conditional on \(P\), \(W\) is centered
Gaussian with covariance \(K(\delta_{ij}P_i - P_i P_j)\), strictly negative
cross-correlations between distinct cycles, and almost-sure absolute
summability with \(\sum_i W_i = 0\). Because rotational symmetry mixes the
macroscopic magnetization direction uniformly on the sphere while total
winding vanishes, the rescaled total down-spin winding
\(X_L = \sum_{C\,\mathrm{down}} w_C\) is strongly non-Gaussian at zero field:
with \(M_z = \sum_i S_i^z\), the pair \((M_z/V, X_L)\) converges jointly in
distribution to \((\rho(\tfrac{1}{2}-r), \sqrt{K r(1-r)}\,Z)\) for
independent \(r \sim \mathrm{Unif}(0,1)\) and \(Z \sim \mathcal{N}(0,1)\). In
particular, the fourth cumulant of \(X_L\) converges to \(K^2/60 > 0\),
yielding the exact temperature- and stiffness-independent ratio
\(\mathbb{E}_0[X_L^4]/\mathbb{E}_0[X_L^2]^2 \to 18/5\) (versus \(3\) for a
Gaussian). Under the scaled magnetic tilt \(\exp(c M_z/V)\) (fixed
\(c \in \mathbb{R}\), expectation \(\mathbb{E}_c\)), the relative partition
function and second and fourth moments of \(X_L\) converge to explicit
functions of \(u = \lvert c\rvert\rho\) via
\(J_n(u) = \int_0^1 \mathrm{e}^{-ur} r^n\,\mathrm{d}r\); taking
\(L\to\infty\) before \(c\to+\infty\) gives
\(c\,\mathbb{E}_c[X_L^2] \to K/\rho\),
\(c^2\,\mathbb{E}_c[X_L^4] \to 6(K/\rho)^2\), and a parameter-free crossover
in the fourth-to-second moment ratio from \(18/5\) to the Laplace value
\(6\). Beyond ranked convergence, for fixed \(j \ge 0\) and ordered
\(j\)-tuples of distinct cycles of prescribed integer lengths
\(k = (k_1,\dots,k_j)\) (counted by \(N_k\), with falling factorials for
repetitions and \(y_L = k/V\) in compact subsets \(Q\) of
\(\{y \in (0,\infty)^j : \sum_a y_a < \rho\}\)), we prove uniform local
limit theorems \(V^j \mathbb{E}_0[N_k] = d_2(y_L) + o(1)\) and
multiplicity-weighted occurrence probabilities
\(b(k) V^j \mathbb{P}(N_k \ge 1) = d_2(y_L) + o(1)\)
(\(b(k) = \prod_{\ell} m_\ell!\), \(m_\ell = \#\{a : k_a = \ell\}\)) with
\(d_2(y) = 2^j(1 - \sum_a y_a/\rho)/\prod_a y_a\), uniform Fourier--Laplace
transforms on compact complex sets and Palm moments (including, for two
distinct cycles of equal length \(k_1 = k_2\), the Palm mixed fourth moment
\(K^2[p^2(1-p)^2 + 2p^4] + o(1)\) at \(p = k_1/(\rho V) \in (0,\tfrac{1}{2})\)),
asymptotic equivalence of occurrence-weighted and conditioned-on-presence
sampling together with complementary \(\mathrm{PD}(2)\) lengths and
conditionally Gaussian joined winding bridges, for every fixed \(m\) uniform
convergence of \(V^m\)-scaled \(m\)-fold forward length differences to mixed
partial derivatives (for tuple densities, weighted transforms and moments, and
their corresponding Palm averages), and for the all-cycle winding energy \(T = \sum_C w_C^2\) both
\(V^j \mathbb{E}_0[N_k T] = d_2(y_L)\,K\bigl(1 - \sum_a (y_{L,a}/\rho)^2 - (\rho - \sum_a y_{L,a})^2/(3\rho^2)\bigr) + o(1)\)
and \(\sup_{n\ge 0,\; y_L\in Q} V^j \mathbb{E}_0[N_k T^2] < \infty\) across
every even box. All results are formally verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Feynman~\cite{Feynman1953} emphasized the role of long permutation cycles in
the statistical mechanics of liquid helium, and Handscomb~\cite{Handscomb1964}
introduced an interchange-operator expansion for the quantum Heisenberg
ferromagnet. In T\'oth's continuous-time representation~\cite{Toth1993} of the
spin-\(1/2\) Heisenberg ferromagnet, the reference process consists of
independent rate-one Poisson exchange clocks on nearest-neighbor bonds, with a
Gibbs weight \(M = 2\) per cycle of the terminal permutation. This cycle
weight separates the spin-\(1/2\) ferromagnet from the unweighted
random-stirring process (\(M = 1\))~\cite{Harris1972,Powers1976} and places it
within the broader family of geometric loop representations for quantum spin
systems~\cite{AizenmanNachtergaele1994,Ueltschi2013}. At sufficiently low
temperatures in three dimensions, the spontaneous magnetization \(m(s) > 0\)
determines the macroscopic cycle density \(\rho = 2m(s) > 0\), while the
static spin stiffness \(K\) (the helicity modulus of
Fisher, Barber, and Jasnow~\cite{FisherBarberJasnow1973}) governs the
long-wavelength spatial winding of those cycles around the periodic torus.

\subsection{Related work}\label{subsec:background}

The study of macroscopic cycles in random permutations connects classical
population-genetics partitions with quantum statistical mechanics. Starting
from the Ewens sampling formula~\cite{Ewens1972}, Kingman introduced the
Poisson--Dirichlet distributions \(\PD(\theta)\)~\cite{Kingman1975,Kingman1977},
Watterson~\cite{Watterson1976} and Handa~\cite{Handa2009} derived their
explicit factorial correlation densities, and Pitman and
Yor~\cite{PitmanYor1997} developed the two-parameter stick-breaking theory.
In probabilistic dynamics, Diaconis, Mayer-Wolf, Zeitouni, and
Zerner~\cite{Diaconis2004} proved that \(\PD(1)\) is the unique invariant law
for uniform split-and-merge transformations, and Schramm~\cite{Schramm2005}
proved \(\PD(1)\) scaling limits for giant-component cycle fractions under
random transpositions on the complete graph. For spatial permutations, Betz and
Ueltschi~\cite{BetzUeltschi2011} established Poisson--Dirichlet limits in a
continuous-space annealed model, while Grosskinsky, Lovisolo, and
Ueltschi~\cite{Grosskinsky2012} carried out a numerical and heuristic analysis
on the three-dimensional cubic lattice. Goldschmidt, Ueltschi, and
Windridge~\cite{GUW2011} studied probabilistic representations of quantum
Heisenberg models (showing \(\eta_\infty \ge \eta_{\mathrm{macro}}\) and
conjecturing \(\PD(\theta)\) macroscopic cycle statistics with heuristic
identification of \(\theta\)). On the complete graph,
Bj\"ornberg~\cite{Bjornberg2015} established the emergence of macroscopic
cycles in weighted interchange, and Bj\"ornberg, Fr\"ohlich, and
Ueltschi~\cite{BFU2020} derived limiting loop transforms consistent with
Poisson--Dirichlet predictions, while Barp, Barp, Briol, and
Ueltschi~\cite{BBBU2015} provided three-dimensional numerical evidence for
\(\PD(1)\) in unweighted interchange and \(\PD(1/2)\) in related loop models.
Crucially, Bj\"ornberg, Mailler, M\"orters, and Ueltschi~\cite{BMMU2020} showed
that the magnetization law induced by fair two-coloring does not uniquely
determine the underlying random partition, highlighting why proving
\(\PD(2)\) cycle statistics goes strictly beyond spherical magnetization laws.
Ioffe and T\'oth~\cite{IoffeToth2020} formulated fixed-time torus conjectures
for random stirring and analyzed the split-and-merge dynamics from a uniform
permutation.

On the quantum Heisenberg side, Bloch's spin-wave theory~\cite{Bloch1930} and
Dyson's microscopic analysis of two-magnon
interactions~\cite{Dyson1956a,Dyson1956b} inspired rigorous free-energy upper
bounds by Conlon and Solovej~\cite{ConlonSolovej1991}, T\'oth's pressure bound
via random interchange~\cite{Toth1993}, and exact leading free-energy
asymptotics by Correggi, Giuliani, and Seiringer~\cite{CGS2015}. For
unweighted random interchange (\(M = 1\)), infinite cycles were proved to be
absent in two dimensions at each fixed finite time~\cite{Misaki2D}, to exist
at sufficiently large fixed times in all dimensions \(d \ge 5\) by Elboim and
Sly~\cite{ElboimSly2024} (who discussed the torus \(\PD(1)\) conjecture in
that preprint), and to exist at sufficiently large fixed times in dimensions
\(d = 3, 4\) in~\cite{Misaki34D}. Recently, Klippel~\cite{Klippel2026} proved
at sufficiently large fixed times in all dimensions \(d \ge 3\) the existence
of infinite cycles, the leading density asymptotic, \(L^2\) convergence of
long-cycle mass, and \(\PD(1)\) ranked convergence in \(\ell^q\) (\(q > 1\))
for unweighted interchange, while a companion paper to the present
work~\cite{MisakiPD3} established in three dimensions the joint scaling limit
of \(\PD(1)\) cycle lengths together with uniformly rooted three-dimensional
Brownian-bridge cycle increments, winding energy fluctuations, and isotropic
diffusivity.

For the spin-\(1/2\) Heisenberg ferromagnet (\(M = 2\)), recent preprints
established translation-invariant spontaneously magnetized zero-field KMS
states in \(d \ge 3\)~\cite{OpenAI2026a}, the three-dimensional even-torus
spherical magnetization law~\cite{OpenAI2026b}, and finite-range low-temperature
free-energy and magnetization expansions together with the spherical
magnetization law~\cite{Goel2026}. Our companion paper~\cite{MisakiDyson}
proved on three-dimensional even cubic tori at sufficiently large fixed \(s\)
the positive spontaneous magnetization \(m(s) > 0\), exponential concentration
for normalized centered spin statistics \(V^{-1}\sum_i f_i S_i^z\) on regular
block partitions and for the total-spin radius \(J/V\) around \(m(s)\), convergence of long-cycle mass to
\(\rho = 2m(s)\) with exponential tails, uniqueness and sublattice ergodicity
of the infinite-volume clock measure arising from even-torus cylinder limits,
positivity and exact winding equivalence of the static spin stiffness
\(K(\beta, \tx) > 0\), and Dyson's \(s^{-5/2}\) scattering correction in the
stiffness; the fixed-temperature core of~\cite{MisakiDyson} supplies the
upstream order and stiffness inputs used throughout the present work.

In closely related work, first archived on December~29, 2026, Peng and
Wu~\cite{PengWu2027} proved the \(2m\,\PD(2)\) limit for the ranked
cycle-volume fractions of three-dimensional two-color interchange at
sufficiently large fixed exchange time (their parameter \(\beta\) corresponds
to our \(s = \beta \tx\)), along all integer side lengths \(L \to \infty\)
(with \(1 - 2m \asymp s^{-3/2}\)). Their results also describe local cycle
occupations in growing boxes and establish long-range order and normalized
\(\PD(N)\) shapes for integer cycle weights \(N \ge 3\). Both approaches use
local reconnections governed by Ewens permutations. Our results concern the
two-color model on even tori and identify the joint law of ranked cycle
lengths and single-axis spatial windings in \(\ell^2 \times \ell^2\) with
almost-sure zero-sum conservation. We further establish exact integer-length
local limit theorems and uniform Fourier--Laplace transforms with Palm
exponential moments, the local limit and uniform second-moment control for the
all-cycle winding energy at prescribed integer lengths, occurrence-versus-history
conditioning together with residual \(\PD(2)\) partitions and conditionally
Gaussian joined winding bridges, arbitrary-order discrete lattice partial
differences inside the open simplex, scaled-field winding curves and the
zero-field joint magnetization--winding law, and complete machine verification
in Lean~4.36.0.

\subsection{Physical overview}\label{subsec:overview}

Passing from unweighted random stirring (\(M = 1\)) to the spin-\(1/2\)
Heisenberg ferromagnet (\(M = 2\)) changes both the macroscopic cycle geometry
and the spin-winding observables. First, weighting each cycle by \(2\) shifts
the Poisson--Dirichlet parameter from \(\theta = 1\) to \(\theta = 2\).
Because \(\E[\sum_i P_i^2] = (1 + \theta)^{-1}\) under \(\PD(\theta)\), the
dimensionless diagonal bridge factor \(\E[\sum_i P_i(1 - P_i)]\) increases
from \(1/2\) (at \(M = 1\)) to \(2/3\) (at \(M = 2\)), so the thermodynamic
zero-field winding energy equals \(\tfrac{2}{3} K\) (eight-thirds of the
spin-generator stiffness \(\rho_s = K/4\)). Second, every nearest-neighbor
swap moves two labels in opposite directions across a bond, so the sum of all
cycle windings vanishes identically in every finite-volume configuration. In
the scaling limit, this conservation law survives on the infinite ranked
sequence as exact almost-sure unconditional cancellation
\(\sum_{i=0}^\infty W_i = 0\), while the Gaussian bridge kernel produces
strictly negative cross-covariances \(-K P_i P_j < 0\) between distinct
cycles, coupling a fixed tuple of prescribed integer-length cycles to every
remaining macroscopic cycle in the background sea. Conditioned on \(j\) cycles
of macroscopic fractions \(y_1, \dots, y_j\) with residual mass
\(r = \rho - \sum_a y_a > 0\), the mean all-cycle winding energy
\(T = \sum_C w_C^2\) shifts continuously from \(\tfrac{2}{3} K\) (at \(j = 0\))
to \(K\bigl(1 - \sum_a (y_a/\rho)^2 - r^2/(3\rho^2)\bigr)\), reflecting the
\(\PD(2)\) second-moment contribution \(r^2/3\) of the unconditioned background.

Third, assigning binary spin colors to the cycles turns the global winding
bridge directly into a macroscopic observable of \(\mathrm{SU}(2)\) continuous
symmetry breaking. Conditioned on the down-spin fraction \(r \in [0, 1]\)
among macroscopic cycles, the magnetization density is
\(\mathcal M = \rho(\half - r)\) and the total down-spin winding \(W_-\) is
centered Gaussian with variance \(K r(1 - r)\). At zero field, \(r\) is
uniform on \([0, 1]\), so the marginal law of \(W_-\) is a non-Gaussian
variance mixture with variance \(K/6\), fourth moment \(K^2/10\), fourth
cumulant \(K^2/60 > 0\), and the exact temperature- and stiffness-independent
fourth-to-second moment ratio \(R_4/R_2^2 \to 18/5\) (compared with \(3\) for
a Gaussian, giving excess kurtosis \(3/5\)). Under the scaled field tilt
\(\exp(c\,\mathcal M)\) (equivalently a uniform scaled magnetic field
\(h_L = c/V\) coupled to total magnetization \(M_z\)), the density of \(r\) is
proportional to \(\ee^{-c\rho r}\), while color reversal reduces the even
winding moments to functions of \(u = \abs{c}\rho\). As
\(u \to \infty\) after the thermodynamic limit, the rescaled winding
\(\sqrt{u}\,W_-\) approaches a symmetric Laplace law of variance \(K\),
producing a monotonic parameter-free crossover in \(R_4/R_2^2\) from \(18/5\)
to \(6\).

The remainder of the paper is organized as follows. Section~\ref{sec:model}
defines the microscopic two-color interchange model, records the upstream
order and stiffness inputs, and states all six main theorems
(Theorems~\ref{thm:hilbert}--\ref{thm:squares}). Section~\ref{sec:polarized}
derives the polarized second and fourth down-spin winding responses and the
resulting arc self-averaging criteria. Section~\ref{sec:bridge} proves
finite-rank reconnection transfer, the projective infinite Gaussian bridge,
almost-sure zero-sum conservation, and \(\ell^2 \times \ell^2\) convergence.
Section~\ref{sec:local} develops discrete Fourier inversion on the length
lattice, complex-angle interpolation, Palm exponential moments, equal-length
fourth moments, arbitrary-order lattice partial differences, and the
fair-sign all-cycle winding-energy analysis proving Theorem~\ref{thm:squares}.
Section~\ref{sec:conditioning} proves occurrence-versus-history equivalence,
complementary \(\PD(2)\) partitions, and the conditionally Gaussian joined
winding bridge. Section~\ref{sec:spin-laws} establishes the exact fixed-field
crossover curves, the zero-field \(18/5\) moment ratio, and the joint
magnetization--winding law. Section~\ref{sec:discussion} discusses physical
implications, experimental and numerical context, and scope boundaries.
Appendix~\ref{app:verification} documents the Lean~4.36.0 formalization, the
16 dual-kernel comparison suites, and the complete theorem concordance.

\section{Main Results}\label{sec:model}

\subsection{Two-color random-interchange observables}\label{subsec:micro-model}

For each integer \(n \in \Nat\), let \(L = 2(n + 2) \ge 4\) be an even side
length and let \(\Lambda_L = (\Z/L\Z)^3\) be the simple cubic torus of volume
\(V = L^3\). Write \(\mathcal E_L = \Lambda_L \times \{0, 1, 2\}\) for the set
of \(3V\) undirected nearest-neighbor bonds, each oriented in its positive
coordinate direction \(e = (x, a)\) connecting \(x\) to
\(x' = x + \hat e_a \pmod L\). On the spin-\(1/2\) Hilbert space
\((\C^2)^{\otimes \Lambda_L}\), the nearest-neighbor ferromagnetic Heisenberg
Hamiltonian with exchange coupling \(\tx > 0\) is
\begin{equation}\label{eq:hamiltonian}
  H_L(\tx) = -\tx \sum_{e \in \mathcal E_L} P_e,
\end{equation}
where \(P_e\) exchanges the spin states at the two endpoints of bond \(e\)
(\(P_{xy} = \half(1 + \boldsymbol{\sigma}_x \cdot \boldsymbol{\sigma}_y)\)).
At inverse temperature \(\beta > 0\), the dimensionless exchange time is
\(s = \beta \tx > 0\).

In T\'oth's continuous-time random-interchange representation~\cite{Toth1993},
each bond \(e \in \mathcal E_L\) carries an independent rate-one Poisson clock
over \([0, s]\). Integrating over ordered arrival times assigns to every
chronological bond word \(w = (k; e_0, \dots, e_{k-1}) \in \mathcal H_L = \bigsqcup_{k \ge 0} \mathcal E_L^k\)
the Poisson prior weight
\begin{equation}\label{eq:prior-law}
  \pi_s(w) = \ee^{-3 V s} \frac{s^k}{k!},
  \qquad
  \Prob_{L,s}(w) = \frac{\pi_s(w)\, 2^{\abs{\mathcal C(\sigma_w)}}}{\mathcal Z_L(s)},
  \qquad
  \mathcal Z_L(s) = \sum_{w \in \mathcal H_L} \pi_s(w)\, 2^{\abs{\mathcal C(\sigma_w)}},
\end{equation}
where \(\sigma_w = \tau_{e_{k-1}} \cdots \tau_{e_0}\) is the terminal
permutation on \(\Lambda_L\) (with \(\tau_e\) swapping the endpoints of \(e\))
and \(\mathcal C(\sigma_w)\) is the set of cycles of \(\sigma_w\). We write
\(\E_{L,s}[\cdot]\) for expectation under the zero-field two-color probability
law \(\Prob_{L,s}\).

To record spatial winding along the first coordinate axis \(a = 0\), define
for each bond \(e = (x, a)\) and site \(i \in \Lambda_L\) the signed seam step
\(\delta_0(e, i) = \ind_{a = 0,\, x_0 = L - 1}(\ind_{i = x} - \ind_{i = x'})\),
which equals \(+1\) when a label crosses the periodic seam from \(L - 1\) to
\(0\), \(-1\) for the reverse crossing, and \(0\) otherwise. Accumulating
\(\delta_0\) along the chronological trajectory of \(i\) under \(w\) and
summing over all sites in a cycle \(C \in \mathcal C(\sigma_w)\) produces the
integer cycle winding \(W_C(w) \in \Z\). Because every swap moves two labels
across a bond in opposite directions,
\begin{equation}\label{eq:zero-winding-finite}
  \sum_{C \in \mathcal C(\sigma_w)} W_C(w) = 0
\end{equation}
holds identically for every history \(w \in \mathcal H_L\). We rescale each
cycle's winding and length, and define the total all-cycle winding energy, by
\begin{equation}\label{eq:rescaled-obs}
  w_C = \frac{W_C(w)}{\sqrt{\beta L}},
  \qquad
  y_C = \frac{\abs{C}}{V},
  \qquad
  T(w) = \sum_{C \in \mathcal C(\sigma_w)} w_C^2.
\end{equation}
Ordering the cycles of \(\sigma_w\) by nonincreasing cardinality
\(Y_0(w) \ge Y_1(w) \ge \cdots\) (breaking equal-length ties by a deterministic
total order on cycles and padding ranks \(i \ge \abs{\mathcal C(\sigma_w)}\)
with zero) yields the ranked volume-fraction sequence \(Y(w) = (Y_i(w))_{i \ge 0}\)
and the matching ranked winding sequence \(W^{\mathrm{rk}}(w) = (w_{C_i})_{i \ge 0}\).

To couple the cycle geometry to spin magnetization and external fields, assign
to each cycle \(C \in \mathcal C(\sigma_w)\) an independent fair binary spin
color \(b_C \in \{\mathrm{up}, \mathrm{down}\}\) with probability \(1/2\)
each (magnetic charge \(+1/2\) for up and \(-1/2\) for down). The resulting
magnetization density and total down-spin rescaled winding are
\begin{equation}\label{eq:mag-down-def}
  \mathcal M(w, b) = \frac{1}{2} \sum_{C \in \mathcal C(\sigma_w)}
    \bigl(\ind_{b_C = \mathrm{up}} - \ind_{b_C = \mathrm{down}}\bigr) y_C \in \bigl[-\half, \half\bigr],
  \qquad
  W_-(w, b) = \sum_{C : b_C = \mathrm{down}} w_C.
\end{equation}
For any fixed real scaled field parameter \(c \in \R\) (corresponding to
inserting \(\exp((c/V) M_z)\) with \(M_z = \sum_i S_i^z\) into the trace) and
nonnegative integer \(j\), define the unnormalized and normalized down-spin
winding moments by
\begin{equation}\label{eq:field-responses}
  \widetilde R_j(s, \beta, c, L)
    = \E_{L,s}\!\left[\E_b\!\left[\ee^{c\,\mathcal M(w, b)}\, W_-(w, b)^j\right]\right],
  \qquad
  R_j(s, \beta, c, n)
    = \frac{\widetilde R_j(s, \beta, c, 2(n+2))}{\widetilde R_0(s, \beta, c, 2(n+2))},
\end{equation}
where \(\E_b\) averages over fair independent cycle colorings. Positive \(c\)
biases down spins toward the minority and negative \(c\) biases them toward
the majority (both outcomes remaining possible at finite \(c\)). By global
color reversal and~\eqref{eq:zero-winding-finite},
\(\mathcal M \mapsto -\mathcal M\) and \(W_- \mapsto -W_-\), so every even raw
moment is symmetric in \(c\):
\(\widetilde R_{2m}(s, \beta, -c, L) = \widetilde R_{2m}(s, \beta, c, L)\).

\subsection{Upstream low-temperature parameters}\label{subsec:upstream}

Let \(p(s, h) = \lim_{n \to \infty} V^{-1} \log \Tr \exp(s \sum_e P_e + h M_z)\)
be the infinite-volume pressure along even tori \(L = 2(n + 2)\), and let
\(m(s) = \partial_{h+} [p(s, h) - p(s, 0)]\big|_{h = 0}\) be the spontaneous
magnetization. Let
\begin{equation}\label{eq:A-stiff}
  A_L(\beta, \tx) = \frac{1}{\beta L}\,\E_{L,\beta\tx}\!\left[\sum_{C \in \mathcal C(\sigma_w)} W_C^2\right]
    = \E_{L,\beta\tx}\bigl[T(w)\bigr].
\end{equation}
The fixed-temperature results of~\cite{MisakiDyson} establish that there exists
a threshold \(s_0 > 0\) such that for every fixed \(s \ge s_0\) and all
\(\beta, \tx > 0\) with \(\beta \tx = s\):
\begin{enumerate}
  \item \emph{Macroscopic cycle density:} \(m(s) > 0\), so
  \(\rho = \rho(s) = 2m(s) \in (0, 1]\), and the fraction \(M_L(r)\) of torus
  sites belonging to cycles of length at least \(r\) obeys asymmetric
  exponential concentration around \(\rho\): for every \(\varepsilon > 0\)
  there exist constants \(C, c_1, c_2 > 0\) such that
  \(\Prob_{L,s}(M_L(r) < \rho - \varepsilon) \le C \ee^{-c_1 \min(L, V/r)}\)
  and, for sufficiently large \(r\),
  \(\Prob_{L,s}(M_L(r) > \rho + \varepsilon) \le \ee^{-c_2 V}\). In particular,
  \(M_L(r_n) \to \rho\) in probability along any cutoff \(r_n \to \infty\)
  with \(r_n = o(V)\).
  \item \emph{Positive static spin stiffness:} the thermodynamic spin stiffness
  \begin{equation}\label{eq:K-def}
    K = K(\beta, \tx) = \lim_{n \to \infty} \frac{3}{2} A_{2(n+2)}(\beta, \tx) > 0
  \end{equation}
  exists, is strictly positive, agrees with the ordered transverse Pauli-twist
  response \(\lim_{h \downarrow 0} \lim_{n \to \infty} R_y(L_n; \beta, \tx, h V_n)\),
  where for \(\alpha \in \{x, y, z\}\) the Pauli-twisted response at field
  \(c/V\) is
  \(R_\alpha(L; \beta, \tx, c) = -(\beta L)^{-1} \operatorname{Re}\bigl(Z_\alpha''(0; c)/Z_\alpha(0; c)\bigr)\)
  (with \(R_y(L; \beta, \tx, 0) = A_L(\beta, \tx)\); Pauli twist charges are
  \(\pm 1\), so \(K = 4\rho_s\) is four times the spin-generator helicity
  modulus~\cite{FisherBarberJasnow1973}, and the limit is taken over
  \(0 < h \le 1\)), and the multiplicity-weighted highest-weight longitudinal
  twist response \(B_L(s) = \sum_J (2J + 1)\, k_z(J, J)\) (defined via the
  unit-temperature sector stresses \(k_\alpha(J, q)\) in
  Section~\ref{subsec:second-response}) vanishes as \(n \to \infty\).
  \item \emph{Stationary clocks and spin concentration:} there exist constants
  \(N(s) \ge 4\) and \(C_s > 0\) such that for every partition of \(\Lambda_L\)
  into blocks \(D\) at scale \(N(s) \le R \le L\) satisfying
  \(\abs{D} \ge R^3/8\) and maximum lifted coordinate separation at most \(4R\)
  within each cell, and every deterministic weight \(f\) with \(\abs{f_i} \le 1\)
  and \(\sum_{i \in D} f_i = 0\) on each cell, the normalized spin statistic
  satisfies
  \(\Prob(\abs{V^{-1}\sum_{i \in \Lambda_L} f_i S_i^z} > 2 C_s/(\varepsilon \log R)) \le 2\exp(-V/R^{2+\varepsilon})\)
  for every \(0 < \varepsilon \le 1/2\); the total-spin Casimir radius \(J/V\)
  concentrates exponentially around \(m(s)\); and finite-volume cylinder
  expectations along even tori (refined on \(n!\)-subdivided time bins)
  converge to a unique infinite-volume clock probability measure on bond-bin
  histories that is ergodic under every sublattice \(d\Z^3\) (\(d \ge 1\)).
\end{enumerate}
In particular, since fair coloring gives
\(\E_b[W_-^2] = \frac{1}{4}\sum_C w_C^2\) on every history, the zero-field
down-spin variance satisfies the exact finite-volume identity
\(6 R_2(s, \beta, 0, n) = \frac{3}{2} A_{2(n+2)}(\beta, \tx)\), and hence
\(R_2(s, \beta, 0, n) \to K/6\) as \(n \to \infty\).

\subsection{Poisson--Dirichlet partition space}\label{subsec:pd-kernels}

Let \(\Delta_\downarrow = \{v \in [0, 1]^\Nat : v_0 \ge v_1 \ge \cdots \ge 0,\ \sum_{i \ge 0} v_i \le 1\}\)
be the compact metrizable space of ranked sub-probability partitions endowed
with the product (coordinatewise) topology. The Poisson--Dirichlet distribution
\(\PD(2)\) on \(\Delta_\downarrow\) is the law of the decreasing rearrangement
of the \(\mathrm{GEM}(2)\) stick-breaking sequence
\(G_m = U_m \prod_{r=0}^{m-1} (1 - U_r)\), where \((U_m)_{m \ge 0}\) are i.i.d.\
\(\mathrm{Beta}(1, 2)\) random variables on \([0, 1]\) with density
\(2(1 - u)\,\dd u\). Under \(\PD(2)\), almost every partition \(P\) satisfies
\(\sum_{i \ge 0} P_i = 1\), \(P_0 > P_1 > \cdots > 0\), and
\(\sum_{i \ge 0} \sqrt{P_i} < \infty\).

Given \(K \ge 0\) and \(v \in \Delta_\downarrow\), define the symmetric
positive semidefinite bridge covariance function on \(\Nat \times \Nat\) by
\begin{equation}\label{eq:bridge-cov}
  \Gamma_K(v)_{ij} = K\bigl(\delta_{ij} v_i - v_i v_j\bigr).
\end{equation}
For each finite index set \(S \subset \Nat\), let \(\nu_{K,S}(v, \cdot)\) be
the centered multivariate Gaussian probability measure on \(\R^S\) with
covariance matrix \((\Gamma_K(v)_{ij})_{i,j \in S}\). These finite-dimensional
kernels form a projective family as \(S\) varies and therefore extend by
Kolmogorov's theorem to a Markov kernel \(\nu_K(v, \cdot)\) from
\(\Delta_\downarrow\) to \(\R^\Nat\) satisfying
\(\int w_i w_j\,\nu_K(v, \dd w) = \Gamma_K(v)_{ij}\) for all \(i, j \in \Nat\).

For integer-length local limits, fix \(j \in \Nat\) and write
\begin{equation}\label{eq:interior-simplex}
  \mathcal U_j(\rho) = \Bigl\{y \in \R^j : y_a > 0 \text{ for all } 1 \le a \le j,\ \sum_{a=1}^j y_a < \rho\Bigr\}
\end{equation}
for the open length simplex. On \(\mathcal U_j(\rho)\), define the
\(\PD(2)\) factorial correlation density~\cite{Watterson1976,Handa2009} and
finite-tuple bridge covariance by
\begin{equation}\label{eq:density-bridge-def}
  d_2(\rho; y) = \frac{2^j}{\prod_{a=1}^j y_a}\left(1 - \frac{1}{\rho}\sum_{a=1}^j y_a\right),
  \qquad
  \Sigma_{K,\rho}(y)_{ab} = K\left(\delta_{ab}\frac{y_a}{\rho} - \frac{y_a y_b}{\rho^2}\right)
\end{equation}
(with empty products equal to \(1\) and empty sums equal to \(0\) when \(j = 0\)).
For \(y \in \mathcal U_j(\rho)\) and \(K \ge 0\), let
\(\gamma_{K,\rho}(y) = \mathcal N(0, \Sigma_{K,\rho}(y))\) be the centered
Gaussian law on \(\R^j\), whose entire Fourier--Laplace transform is
\begin{equation}\label{eq:complex-char-limit}
  \Phi_{K,\rho}(y; \theta)
    = \exp\!\left(-\frac{K}{2}\left(\sum_{a=1}^j \frac{y_a}{\rho}\,\theta_a^2
      - \left(\sum_{a=1}^j \frac{y_a}{\rho}\,\theta_a\right)^2\right)\right),
  \qquad \theta \in \C^j.
\end{equation}

\subsection{Six main theorems}\label{subsec:main-theorems}

Throughout Theorems~\ref{thm:hilbert}--\ref{thm:squares}, all finite-volume
limits run over even periodic cubic tori \(L = 2(n+2) \ge 4\) (\(n \to \infty\),
\(V = L^3\)), and the phrase ``for all sufficiently large \(s\)'' means there
exists an existential threshold \(s_* > 0\) (independent of the factorization
\(s = \beta \tx\) with \(\beta, \tx > 0\)) such that the statement holds for
every \(s \ge s_*\) and every \(\beta, \tx > 0\) with \(\beta \tx = s\). We
abbreviate \(\rho = 2m(s)\) and \(K = K(\beta, \tx)\).

\begin{theorem}[All-rank \(\PD(2)\) lengths and conditionally Gaussian winding bridge]\label{thm:hilbert}
For all sufficiently large \(s\) and every \(\beta, \tx > 0\) with
\(\beta \tx = s\), one has \(\rho \in (0, 1]\), \(K > 0\), and the following
convergence statements hold along \(L = 2(n+2) \to \infty\):
\begin{enumerate}
  \item \emph{Finite-rank joint convergence.} For every finite index set
  \(S \subset \Nat\), the finite-rank observation
  \(\bigl((Y_i(w))_{i \in S},\, (W^{\mathrm{rk}}_i(w))_{i \in S}\bigr)\) under
  \(\Prob_{L,s}\) converges weakly in \(\R^S \times \R^S\) to the pushforward
  of \(\PD(2) \otimes \nu_{K,S}\) under \((P, W) \mapsto ((\rho P_i)_{i \in S}, (W_i)_{i \in S})\),
  with exact convergence of joint characteristic functions.

  \item \emph{All-rank \(\ell^2 \times \ell^2\) convergence and zero-sum conservation.}
  Embedding finite-volume sequences into the separable Hilbert product space
  \(\ell^2(\Nat) \times \ell^2(\Nat)\), the law of
  \(\bigl(Y(w), W^{\mathrm{rk}}(w)\bigr)\) under \(\Prob_{L,s}\) converges
  weakly in \(\ell^2(\Nat) \times \ell^2(\Nat)\) to the pushforward
  \(\mu_{\rho, K}\) of \(\PD(2) \otimes \nu_K\) under
  \((P, W) \mapsto (\rho P, W)\). Moreover, for \(\PD(2)\)-almost every \(P\)
  and \(\nu_K(P, \cdot)\)-almost every \(W\), the winding sequence \(W\) is
  absolutely summable and satisfies exact total winding conservation:
  \begin{equation}\label{eq:exact-zero-sum}
    \sum_{i=0}^\infty \abs{W_i} < \infty,
    \qquad
    \sum_{i=0}^\infty W_i = 0.
  \end{equation}

  \item \emph{Exponential-growth test functions and energy trace.}
  For every continuous function \(f : \ell^2(\Nat) \times \ell^2(\Nat) \to \R\)
  and constants \(C \in \R\), \(R \ge 0\) such that
  \(\abs{f(y, w)} \le C \exp(R \norm{w}_2)\) whenever \(\norm{y}_2 \le 1\),
  one has \(f \in L^1(\mu_{\rho, K})\) and
  \begin{equation}\label{eq:hilbert-exp-test}
    \lim_{n \to \infty} \E_{L,s}\!\left[f\bigl(Y(w), W^{\mathrm{rk}}(w)\bigr)\right]
      = \int_{\ell^2 \times \ell^2} f\,\dd\mu_{\rho, K}.
  \end{equation}
  In addition, for every continuous test function
  \(\varphi \in C(\Delta_\downarrow, \R)\), the total winding energy tested
  against the ranked lengths satisfies
  \(\E_{L,s}[\varphi(Y(w))\, T(w)] \to K \int \varphi(\rho P) \sum_{i \ge 0} P_i(1 - P_i)\,\dd\PD(2)(P)\).
\end{enumerate}
\end{theorem}

Note that the length component in Theorem~\ref{thm:hilbert}(2) is formulated in
\(\ell^2(\Nat)\) rather than \(\ell^1(\Nat)\): on every finite torus
\(\sum_i Y_i(w) = 1\), whereas the macroscopic limit has total mass
\(\sum_i \rho P_i = \rho\) (obstructing \(\ell^1\) convergence whenever
\(\rho < 1\), as occurs at positive temperature), while cycles below any
cutoff \(r_n = o(V)\) have vanishing squared \(\ell^2\) norm bounded by
\(r_n / V\).

For exact integer-length statistics, fix \(j \in \Nat\) and a requested tuple
of nonnegative integers \(k = (k_1, \dots, k_j) \in \Nat^j\). Write
\(\mathcal M(\sigma, k)\) for the set of injective maps
\(m : \{1, \dots, j\} \hookrightarrow \mathcal C(\sigma)\) such that
\(\abs{m(a)} = k_a\) for every \(1 \le a \le j\), and let
\(N_k(\sigma) = \abs{\mathcal M(\sigma, k)}\) denote the number of ordered
distinct \(j\)-tuples of cycles realizing the exact lengths \(k\). If
\(\nu_\ell(\sigma)\) is the multiplicity of length-\(\ell\) cycles in
\(\sigma\) and \(m_\ell(k) = \abs{\{a : k_a = \ell\}}\) is the number of times
length \(\ell\) is requested in \(k\), then \(N_k(\sigma)\) factorizes into
falling factorials
\begin{equation}\label{eq:desc-fact}
  N_k(\sigma) = \prod_{\ell \in \operatorname{Im}(k)} (\nu_\ell(\sigma))_{m_\ell(k)},
  \qquad
  (u)_r = u(u-1)\cdots(u-r+1).
\end{equation}
Define the expected tuple count, quadratic marked winding sum, and marked
Fourier--Laplace transform by
\begin{align}
  D_{L,s}(k) &= \E_{L,s}\bigl[N_k(\sigma_w)\bigr], \qquad
  J_{L,s,\beta}(k)_{ab} = \E_{L,s}\!\left[\sum_{m \in \mathcal M(\sigma_w, k)} w_{m(a)} w_{m(b)}\right], \label{eq:D-J-def} \\
  \widehat M_{L,s,\beta}(k; \theta)
    &= \E_{L,s}\!\left[\sum_{m \in \mathcal M(\sigma_w, k)} \exp\!\left(\ii \sum_{a=1}^j \theta_a w_{m(a)}\right)\right],
    \qquad \theta \in \C^j. \label{eq:Mhat-def}
\end{align}
Whenever \(D_{L,s}(k) > 0\) (which holds for every interior point
\(k/V \in \mathcal U_j(\rho)\)), define the occurrence-weighted Palm
probability measure \(\Prob^{\mathrm{Palm}}_{L,s,\beta,k}\) on \(\R^j\) by
\begin{equation}\label{eq:palm-def}
  \int_{\R^j} g(z)\,\dd\Prob^{\mathrm{Palm}}_{L,s,\beta,k}(z)
    = \frac{1}{D_{L,s}(k)}\,\E_{L,s}\!\left[\sum_{m \in \mathcal M(\sigma_w, k)} g\bigl(w_{m(1)}, \dots, w_{m(j)}\bigr)\right].
\end{equation}

\begin{theorem}[Exact integer-length local limits and Palm winding laws]\label{thm:local}
For all sufficiently large \(s\), every \(\beta, \tx > 0\) with
\(\beta \tx = s\), every fixed \(j \in \Nat\), and every compact set
\(Q \subset \mathcal U_j(\rho)\), the following hold uniformly over all
\(k \in \Nat^j\) with \(k/V \in Q\) as \(L = 2(n+2) \to \infty\):
\begin{enumerate}
  \item \emph{Count density and quadratic winding.} One has \(D_{L,s}(k) > 0\)
  for every \(k/V \in Q\), and uniformly over \(k/V \in Q\),
  \begin{equation}\label{eq:integer-density-quad}
    V^j D_{L,s}(k) - d_2(\rho; k/V) \to 0,
    \qquad
    \frac{J_{L,s,\beta}(k)_{ab}}{D_{L,s}(k)} - \Sigma_{K,\rho}(k/V)_{ab} \to 0
  \end{equation}
  for all \(1 \le a, b \le j\), together with
  \(V^j J_{L,s,\beta}(k)_{ab} - d_2(\rho; k/V)\Sigma_{K,\rho}(k/V)_{ab} \to 0\).

  \item \emph{Uniform Fourier--Laplace transforms and Palm exponential moments.}
  For every compact set \(T \subset \C^j\), uniformly over
  \((k/V, \theta) \in Q \times T\),
  \begin{equation}\label{eq:complex-local}
    V^j \widehat M_{L,s,\beta}(k; \theta) - d_2(\rho; k/V)\Phi_{K,\rho}(k/V; \theta) \to 0,
    \qquad
    \frac{\widehat M_{L,s,\beta}(k; \theta)}{D_{L,s}(k)} - \Phi_{K,\rho}(k/V; \theta) \to 0.
  \end{equation}
  Moreover, for every real \(R \in \R\), there exists \(B \ge 0\) such that
  for all sufficiently large \(n\) and all \(k/V \in Q\),
  \begin{equation}\label{eq:palm-exp}
    \int_{\R^j} \exp\!\left(R \sum_{a=1}^j \abs{z_a}\right) \dd\Prob^{\mathrm{Palm}}_{L,s,\beta,k}(z) \le B.
  \end{equation}

  \item \emph{Continuous tests, mixed moments, and equal-length pairs.}
  For every continuous \(g : \R^j \to \R\) satisfying
  \(\abs{g(z)} \le C \exp(R \sum_{a=1}^j \abs{z_a})\) (\(C \ge 0\), \(R \in \R\)),
  the Palm expectation \(\int g\,\dd\Prob^{\mathrm{Palm}}_{L,s,\beta,k}\)
  converges uniformly on \(Q\) to \(\int g\,\dd\gamma_{K,\rho}(k/V)\). In
  particular, every mixed winding monomial \(\prod_{a=1}^j z_a^{d_a}\)
  (\(d \in \Nat^j\)) converges uniformly to its Gaussian-bridge moment; along
  every diverging sequence \(n_i \to \infty\) with \(k^{(i)}/V_i \in Q\)
  converging to \(y\),
  \(\Prob^{\mathrm{Palm}}_{L_i,s,\beta,k^{(i)}} \Rightarrow \gamma_{K,\rho}(y)\);
  and for equal-length distinct pairs \(k = (k_0, k_0)\) with
  \((k_0/V, k_0/V) \in Q \subset \mathcal U_2(\rho)\) and
  \(p = k_0 / (\rho V) \in (0, \half)\),
  \begin{align}
    \frac{\E_{L,s}\!\left[\sum_{m \in \mathcal M(\sigma_w, (k_0, k_0))} w_{m(1)} w_{m(2)}\right]}{\E_{L,s}[\nu_{k_0}(\nu_{k_0}-1)]}
      + K p^2 &\to 0, \label{eq:equal-pair-cov} \\
    \frac{\E_{L,s}\!\left[\sum_{m \in \mathcal M(\sigma_w, (k_0, k_0))} w_{m(1)}^2 w_{m(2)}^2\right]}{\E_{L,s}[\nu_{k_0}(\nu_{k_0}-1)]}
      - K^2\bigl(p^2(1-p)^2 + 2p^4\bigr) &\to 0. \label{eq:equal-pair-fourth}
  \end{align}
\end{enumerate}
\end{theorem}

Next we compare occurrence-weighted sampling with conditioning on the presence
event \(\{N_k(\sigma_w) \ge 1\}\) and analyze the complementary macroscopic
cycles remaining after removing the marked \(j\)-tuple. Define the symmetry
factor for repeated lengths
\begin{equation}\label{eq:label-factor}
  b(k) = \prod_{\ell \in \operatorname{Im}(k)} m_\ell(k)!,
\end{equation}
so \(b(k) = 1\) when all \(k_a\) are distinct, \(b(k) = j!\) when all \(k_a\)
coincide, and \(b(k) = 2\) for an equal-length pair \((k_0, k_0)\). Let
\(p_{L,s}(k) = \Prob_{L,s}(N_k(\sigma_w) \ge 1)\). Whenever a history \(w\)
satisfies \(N_k(\sigma_w) \ge 1\) and a marked tuple
\(m \in \mathcal M(\sigma_w, k)\) is selected, deleting the \(j\) marked
cycles leaves the complementary cycle set
\(\mathcal C'(\sigma_w, m) = \mathcal C(\sigma_w) \setminus \{m(1), \dots, m(j)\}\).
Sorting the complementary cycles afresh on \(\mathcal C'(\sigma_w, m)\) in
nonincreasing order of length (with a deterministic tie-breaking rule on the
complement, padded with zeros) gives a random partition
\(Y'(w, m) \in \Delta_\downarrow\) and matching complementary rescaled
windings \(W'(w, m) = (W'_0(w, m), W'_1(w, m), \dots)\). For a selection mode
\(\eta \in \{\mathrm{occ}, \mathrm{hist}\}\), whenever the relevant
normalizing constant is strictly positive (\(D_{L,s}(k) > 0\) for
\(\eta = \mathrm{occ}\) and \(p_{L,s}(k) > 0\) for \(\eta = \mathrm{hist}\)),
define the probability law \(\Prob^{(\eta)}_{L,s,\beta,k}\) on pairs \((w, m)\)
with \(m \in \mathcal M(\sigma_w, k)\) by weighting \((w, m)\) proportionally
to \(\Prob_{L,s}(w)\) when \(\eta = \mathrm{occ}\) (occurrence-weighted Palm
sampling, total mass \(D_{L,s}(k)\)) and proportionally to
\(\Prob_{L,s}(w) / N_k(\sigma_w)\) when \(\eta = \mathrm{hist}\) (conditioning
on \(N_k \ge 1\) and selecting one matching tuple uniformly, with zero
contribution from histories with \(N_k = 0\), total mass \(p_{L,s}(k)\)).

\begin{theorem}[Presence probabilities, residual \(\PD(2)\), and joined Gaussian bridge]\label{thm:joined}
For all sufficiently large \(s\) and every \(\beta, \tx > 0\) with
\(\beta \tx = s\):
\begin{enumerate}
  \item \emph{Presence probability and conditioning equivalence.} For every
  fixed \(j \in \Nat\) and compact \(Q \subset \mathcal U_j(\rho)\),
  \(p_{L,s}(k) > 0\) whenever \(k/V \in Q\), and uniformly over \(k/V \in Q\),
  \begin{equation}\label{eq:presence-extra}
    V^j \E_{L,s}\!\left[N_k(\sigma_w)\,\ind_{N_k(\sigma_w) \ne b(k)}\right] \to 0,
    \qquad
    b(k)\, V^j\, p_{L,s}(k) - d_2(\rho; k/V) \to 0.
  \end{equation}
  Moreover, under \(\Prob^{(\mathrm{hist})}_{L,s,\beta,k}\), the marked
  winding expectations of all continuous functions \(g : \R^j \to \R\)
  satisfying \(\abs{g(z)} \le C \exp(R \sum_{a=1}^j \abs{z_a})\)
  (\(C \ge 0\), \(R \in \R\)) converge uniformly on \(Q\) to
  \(\int g\,\dd\gamma_{K,\rho}(k/V)\), and the Fourier--Laplace transforms
  converge uniformly on compact \(Q \times T \subset \mathcal U_j(\rho) \times \C^j\)
  to \(\Phi_{K,\rho}(k/V; \theta)\).

  \item \emph{Complementary \(\PD(2)\) lengths.} Let \(j \in \Nat\),
  \(y \in \mathcal U_j(\rho)\), and \(r = \rho - \sum_{a=1}^j y_a \in (0, \rho]\).
  Along any diverging sequence \(n_i \to \infty\) and integer tuples
  \(k^{(i)} \in \Nat^j\) with \(k^{(i)}/V_i \in \mathcal U_j(\rho)\) for all
  \(i\) and \(k^{(i)}/V_i \to y\), for both selection modes
  \(\eta \in \{\mathrm{occ}, \mathrm{hist}\}\), the law of
  \(\bigl(Y'(w, m), (w_{m(1)}, \dots, w_{m(j)})\bigr)\) under
  \(\Prob^{(\eta)}_{L_i,s,\beta,k^{(i)}}\) converges weakly on
  \(\Delta_\downarrow \times \R^j\) to the product law
  \((r\,\PD(2)) \otimes \gamma_{K,\rho}(y)\), where \(r\,\PD(2)\) is the
  pushforward of \(\PD(2)\) under \(v \mapsto r v\). This convergence extends
  to every continuous \(F : \Delta_\downarrow \times \R^j \to \R\) satisfying
  \(\abs{F(v, z)} \le C \exp(R \sum_{a=1}^j \abs{z_a})\) (\(C \ge 0\),
  \(R \in \R\)), which is integrable under the limiting product measure.

  \item \emph{Joined marked and remaining windings.} Under the same hypotheses
  as in~(2), for every \(p \in \Nat\) and both modes
  \(\eta \in \{\mathrm{occ}, \mathrm{hist}\}\), the joint law of
  \[
    \Bigl(Y'(w, m),\; \bigl(w_{m(1)}, \dots, w_{m(j)},\, W'_0(w, m), \dots, W'_{p-1}(w, m)\bigr)\Bigr)
    \in \Delta_\downarrow \times \R^{j+p}
  \]
  under \(\Prob^{(\eta)}_{L_i,s,\beta,k^{(i)}}\) converges weakly to the
  semidirect product \(\bigl(r\,\PD(2)\bigr) \otimes \mathcal K_{K,\rho,p,y}\),
  where for \(v \sim r\,\PD(2)\), setting
  \(x = (y_1, \dots, y_j, v_0, \dots, v_{p-1}) \in \mathcal U_{j+p}(\rho)\)
  (which holds \(r\,\PD(2)\)-almost surely), the Markov kernel
  \(\mathcal K_{K,\rho,p,y}(v, \cdot)\) is the centered Gaussian distribution
  on \(\R^{j+p}\) with covariance
  \begin{equation}\label{eq:joined-cov}
    \Sigma_{K,\rho}(x)_{ab} = K\left(\delta_{ab}\frac{x_a}{\rho} - \frac{x_a x_b}{\rho^2}\right),
    \qquad 1 \le a, b \le j + p.
  \end{equation}
\end{enumerate}
\end{theorem}

Notice the sharp contrast between parts~(2) and~(3) of Theorem~\ref{thm:joined}:
conditioned on exact marked lengths converging to \(y\), the windings of the
marked cycles are asymptotically independent of the \emph{lengths} of the
complementary cycles, yet remain conditionally Gaussian and negatively
correlated with the \emph{windings} of the \(p\) longest complementary cycles
given \(v \sim r\,\PD(2)\), through the cross-covariance
\(-K y_a v_\ell / \rho^2 < 0\) in~\eqref{eq:joined-cov}.

Next we establish that the local limits of Theorem~\ref{thm:local} hold not
only at zeroth order, but together with forward finite differences of every
fixed order. For any function \(F : \Nat^j \to \R\) (or \(\C\)) and any finite
list of coordinate indices \(D = (a_1, \dots, a_r) \in \{1, \dots, j\}^r\)
(allowing repetitions), define the volume-scaled forward lattice difference
recursively by
\begin{equation}\label{eq:grid-diff}
  \Delta_V^{\varnothing} F(k) = F(k),
  \qquad
  \Delta_V^{(a, D')} F(k) = V\bigl(\Delta_V^{D'} F(k + e_a) - \Delta_V^{D'} F(k)\bigr),
\end{equation}
where \(e_a \in \Nat^j\) is the \(a\)-th standard unit vector (so an
\(r\)-fold difference multiplies by \(V^r\)). Write
\(\partial^D = \partial_{y_{a_1}} \cdots \partial_{y_{a_r}}\) for the
corresponding iterated partial derivative on \(\mathcal U_j(\rho)\).

\begin{theorem}[Arbitrary-order discrete lattice partial differences]\label{thm:diff}
For all sufficiently large \(s\), every \(\beta, \tx > 0\) with
\(\beta \tx = s\), every \(j \in \Nat\), every compact set
\(Q \subset \mathcal U_j(\rho)\), and every finite coordinate list
\(D \in \{1, \dots, j\}^r\):
\begin{enumerate}
  \item \emph{Count, quadratic, and monomial densities.} All iterated partial
  derivatives exist on \(\mathcal U_j(\rho)\), and uniformly over
  \(k/V \in Q\),
  \begin{align}
    \Delta_V^D \bigl(V^j D_{L,s}\bigr)(k) - \partial^D d_2(\rho; k/V) &\to 0, \label{eq:diff-D} \\
    \Delta_V^D \bigl(V^j J_{L,s,\beta}(\cdot)_{ab}\bigr)(k)
      - \partial^D \bigl(d_2(\rho; \cdot)\,\Sigma_{K,\rho}(\cdot)_{ab}\bigr)(k/V) &\to 0 \label{eq:diff-J}
  \end{align}
  for all \(1 \le a, b \le j\). More generally, for every winding monomial
  \(g_d(z) = \prod_{a=1}^j z_a^{d_a}\) (\(d \in \Nat^j\)), both the weighted
  density \(V^j \E_{L,s}[\sum_{m \in \mathcal M(\sigma_w, k)} g_d(w_m)]\) and
  the Palm average \(\int g_d\,\dd\Prob^{\mathrm{Palm}}_{L,s,\beta,k}\) obey
  uniform convergence of \(\Delta_V^D\) to the corresponding \(\partial^D\) of
  their limiting functions on \(Q\), as does the quadratic ratio
  \(J_{L,s,\beta}(k)_{ab} / D_{L,s}(k) \to \Sigma_{K,\rho}(k/V)_{ab}\).

  \item \emph{Fourier--Laplace transforms and conditional ratios.} For every
  compact \(T \subset \C^j\), uniformly over \((k/V, \theta) \in Q \times T\),
  \begin{align}
    \Delta_V^D \bigl(V^j \widehat M_{L,s,\beta}(\cdot; \theta)\bigr)(k)
      - \partial^D \bigl(d_2(\rho; \cdot)\,\Phi_{K,\rho}(\cdot; \theta)\bigr)(k/V) &\to 0, \label{eq:diff-complex} \\
    \Delta_V^D \!\left(\frac{\widehat M_{L,s,\beta}(\cdot; \theta)}{D_{L,s}(\cdot)}\right)(k)
      - \partial^D \Phi_{K,\rho}(\cdot; \theta)(k/V) &\to 0. \label{eq:diff-cond}
  \end{align}
\end{enumerate}
\end{theorem}

We next state the exact scaled-field down-spin winding response curves, the
zero-field fourth cumulant, and the joint law of magnetization density and
down-spin total winding. For \(n \in \Nat\) and \(u \in \R\), define the
truncated exponential moments
\begin{equation}\label{eq:Jn-def}
  J_n(u) = \int_0^1 \ee^{-u r} r^n\,\dd r.
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (7.90,5.55);

  \draw[midgray,densely dashed,line width=0.8pt] (1.10,4.720) -- (7.90,4.720);

  \draw[magblue,line width=1.4pt]
    (1.100,0.950) -- (1.383,1.263) -- (1.667,1.568) -- (1.950,1.859) --
    (2.233,2.130) -- (2.517,2.378) -- (2.800,2.602) -- (3.083,2.801) --
    (3.367,2.976) -- (3.650,3.129) -- (3.933,3.263) -- (4.217,3.380) --
    (4.500,3.482) -- (5.067,3.650) -- (5.633,3.780) -- (6.200,3.884) --
    (6.767,3.967) -- (7.333,4.035) -- (7.900,4.092);

  \draw[violink,densely dotted,line width=1.3pt]
    (1.100,1.704) -- (1.383,1.715) -- (1.667,1.746) -- (1.950,1.798) --
    (2.233,1.866) -- (2.517,1.948) -- (2.800,2.041) -- (3.083,2.142) --
    (3.367,2.247) -- (3.650,2.355) -- (3.933,2.462) -- (4.217,2.567) --
    (4.500,2.669) -- (5.067,2.858) -- (5.633,3.027) -- (6.200,3.176) --
    (6.767,3.305) -- (7.333,3.416) -- (7.900,3.514);

  \draw[verm,dash dot,line width=1.4pt]
    (1.100,0.950) -- (1.383,0.966) -- (1.667,1.011) -- (1.950,1.084) --
    (2.233,1.180) -- (2.517,1.292) -- (2.800,1.417) -- (3.083,1.548) --
    (3.367,1.682) -- (3.650,1.815) -- (3.933,1.944) -- (4.217,2.069) --
    (4.500,2.188) -- (5.067,2.406) -- (5.633,2.598) -- (6.200,2.765) --
    (6.767,2.910) -- (7.333,3.038) -- (7.900,3.149);

  \foreach \x/\y in {2.800/2.602, 4.500/3.482, 6.200/3.884} {
    \fill[magblue] (\x,\y) circle (1.7pt);
  }
  \foreach \x/\y in {2.800/2.041, 4.500/2.669, 6.200/3.176} {
    \node[fill=violink,minimum size=3.0pt,inner sep=0pt] at (\x,\y) {};
  }
  \foreach \x/\y in {2.800/1.417, 4.500/2.188, 6.200/2.765} {
    \draw[verm,fill=white,line width=0.9pt] (\x,\y) circle (1.8pt);
  }
  \draw[violink,->,line width=0.65pt] (1.65,3.55) -- (1.16,1.82);
  \node[anchor=south west,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=violink,align=left] at (1.30,3.58)
    {\(u = 0\):\\[-1pt]\(\kappa_4/(3R_2^2) = \tfrac{1}{5}\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.18,5.48) {(a)};
  \node[anchor=east,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=subgray] at (7.80,4.93)
    {Large-field limit \(= 1\)};

  \draw[magblue,line width=1.4pt] (4.70,1.86) -- (5.18,1.86);
  \fill[magblue] (4.94,1.86) circle (1.6pt);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont] at (5.25,1.86) {\(u R_2 / K\)};

  \draw[violink,densely dotted,line width=1.3pt] (4.70,1.51) -- (5.18,1.51);
  \node[fill=violink,minimum size=2.8pt,inner sep=0pt] at (4.94,1.51) {};
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont] at (5.25,1.51) {\(\kappa_4 / (3 R_2^2)\)};

  \draw[verm,dash dot,line width=1.4pt] (4.70,1.16) -- (5.18,1.16);
  \draw[verm,fill=white,line width=0.85pt] (4.94,1.16) circle (1.6pt);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont] at (5.25,1.16) {\(u^2 R_4 / (6 K^2)\)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (7.90,5.55);
\node[fill=violink,minimum size=3.0pt,inner sep=0pt] at (1.100,1.704) {};
\fill[magblue] (7.900,4.092) circle (1.7pt);
\node[fill=violink,minimum size=3.0pt,inner sep=0pt] at (7.900,3.514) {};
\draw[verm,fill=white,line width=0.9pt] (7.900,3.149) circle (1.8pt);
\foreach \u in {0,2,4,6,8,10,12} {
  \pgfmathsetmacro{\xc}{1.10 + (6.80/12.0)*\u}
  \draw[black,line width=0.55pt] (\xc,0.95) -- (\xc,1.07);
  \draw[black,line width=0.55pt] (\xc,5.55) -- (\xc,5.43);
  \node[anchor=north,font=\scriptsize] at (\xc,0.88) {\u};
}
\foreach \u in {1,3,5,7,9,11} {
  \pgfmathsetmacro{\xc}{1.10 + (6.80/12.0)*\u}
  \draw[black,line width=0.4pt] (\xc,0.95) -- (\xc,1.02);
  \draw[black,line width=0.4pt] (\xc,5.55) -- (\xc,5.48);
}
\foreach \val/\lbl in {0.0/0.0, 0.2/0.2, 0.4/0.4, 0.6/0.6, 0.8/0.8, 1.0/1.0} {
  \pgfmathsetmacro{\yc}{0.95 + (4.60/1.22)*\val}
  \draw[black,line width=0.55pt] (1.10,\yc) -- (1.22,\yc);
  \draw[black,line width=0.55pt] (7.90,\yc) -- (7.78,\yc);
  \node[anchor=east,font=\scriptsize] at (1.03,\yc) {\lbl};
}
\foreach \val in {0.1,0.3,0.5,0.7,0.9,1.1} {
  \pgfmathsetmacro{\yc}{0.95 + (4.60/1.22)*\val}
  \draw[black,line width=0.4pt] (1.10,\yc) -- (1.17,\yc);
  \draw[black,line width=0.4pt] (7.90,\yc) -- (7.83,\yc);
}
\node[font=\footnotesize] at (4.50,0.30) {Scaled field parameter \(u = \abs{c}\rho\)};
\node[rotate=90,font=\footnotesize] at (0.28,3.25) {Dimensionless winding ratio};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.75,5.55) {(b)};

\def\bx{9.00}
\def\bw{5.80}
\fill[magfill] (9.00,4.42) rectangle (10.90,4.88);
\fill[vermfill] (10.90,4.42) rectangle (12.03,4.88);
\fill[violfill] (12.03,4.42) rectangle (12.66,4.88);
\fill[softgray] (12.66,4.42) rectangle (13.524,4.88);
\draw[black,line width=0.65pt] (9.00,4.42) rectangle (14.80,4.88);
\draw[black,line width=0.55pt] (10.90,4.42) -- (10.90,4.88);
\draw[black,line width=0.55pt] (12.03,4.42) -- (12.03,4.88);
\draw[black,line width=0.55pt] (12.66,4.42) -- (12.66,4.88);
\draw[black,densely dashed,line width=0.65pt] (13.524,4.35) -- (13.524,4.95);

\node[font=\scriptsize,text=magblue] at (9.95,4.65) {\(\rho P_0\)};
\node[font=\scriptsize,text=verm] at (11.465,4.65) {\(\rho P_1\)};
\node[font=\scriptsize,text=violink] at (12.345,4.65) {\(\rho P_2\)};
\node[font=\scriptsize,text=subgray] at (13.09,4.65) {\(\cdots\)};
\node[font=\scriptsize,text=subgray] at (14.16,4.65) {\(1 - \rho\)};

\draw[black,line width=0.5pt] (9.00,5.02) -- (9.00,5.12) -- (13.524,5.12) -- (13.524,5.02);
\node[anchor=south,font=\fontsize{6.5pt}{7.5pt}\selectfont] at (11.26,5.14)
  {Macroscopic \(\rho\,\PD(2)\)};
\node[anchor=south,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=subgray] at (14.16,5.04)
  {Micro};

\draw[midgray,densely dashed,line width=0.6pt] (9.00,2.35) -- (13.68,2.35);
\node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=subgray] at (13.74,2.35) {\(\sum_i W_i = 0\)};

\draw[midgray,dotted,line width=0.5pt] (9.00,4.36) -- (9.00,2.35);
\draw[midgray,dotted,line width=0.5pt] (10.90,4.36) -- (10.90,3.45);
\draw[midgray,dotted,line width=0.5pt] (12.03,4.36) -- (12.03,2.05);
\draw[midgray,dotted,line width=0.5pt] (12.66,4.36) -- (12.66,2.52);
\draw[midgray,dotted,line width=0.5pt] (13.524,4.36) -- (13.524,2.35);

\draw[magblue,line width=1.45pt] (9.00,2.35) -- (10.90,3.45);
\draw[verm,line width=1.45pt] (10.90,3.45) -- (12.03,2.05);
\draw[violink,line width=1.45pt] (12.03,2.05) -- (12.66,2.52);
\draw[subgray,densely dashed,line width=1.1pt] (12.66,2.52) -- (13.10,2.24) -- (13.34,2.40) -- (13.524,2.35);

\fill[black] (9.00,2.35) circle (1.9pt);
\fill[magblue] (10.90,3.45) circle (1.9pt);
\draw[verm,fill=white,line width=0.95pt] (12.03,2.05) circle (1.9pt);
\fill[violink] (12.66,2.52) circle (1.9pt);
\fill[black] (13.524,2.35) circle (1.9pt);

\node[anchor=south east,font=\scriptsize,text=magblue] at (10.12,2.92) {\(W_0\)};
\node[anchor=west,font=\scriptsize,text=verm] at (11.46,2.88) {\(W_1\)};
\node[anchor=north,font=\scriptsize,text=violink] at (12.34,2.02) {\(W_2\)};

\node[anchor=north,font=\fontsize{6.8pt}{8.0pt}\selectfont,align=center] at (11.90,1.58)
  {\(\Cov(W_i, W_j \mid P) = K(\delta_{ij} P_i - P_i P_j)\)\\[2pt]
   \textcolor{verm}{\(\Cov(W_i, W_j \mid P) = -K P_i P_j < 0 \quad (i \ne j)\)}};
\end{tikzpicture}
\caption{Scaled-field winding responses and the conditionally Gaussian
\(\PD(2)\) bridge. (a)~Exact limiting dimensionless ratios from
Theorem~\ref{thm:field} versus \(u = \abs{c}\rho\): rescaled second response
\(u R_2 / K = u(J_1 - J_2)/J_0\) (solid blue, filled circles), rescaled fourth
response \(u^2 R_4 / (6K^2) = \half u^2(J_2 - 2J_3 + J_4)/J_0\) (dash-dot
vermilion, open circles), and normalized excess kurtosis
\(\kappa_4 / (3 R_2^2) = R_4 / (3 R_2^2) - 1\) (dotted violet, squares), where
\(\kappa_4 = R_4 - 3 R_2^2\). At \(u = 0\), uniform \(\mathrm{SU}(2)\)
magnetization mixing gives the temperature- and stiffness-independent ratio
\(R_4/R_2^2 = 18/5\) (\(\kappa_4 = K^2/60 > 0\), \(\kappa_4 / (3 R_2^2) = 1/5\));
as \(u \to \infty\), \(R_4/R_2^2 \to 6\) and all three curves approach \(1\),
matching the exponential-variance Laplace limit.
(b)~Schematic of Theorem~\ref{thm:hilbert}: the macroscopic mass
\(\rho = 2m(s)\) splits into \(\PD(2)\) slabs \((\rho P_i)_{i \ge 0}\)
alongside microscopic mass \(1 - \rho\), while the cumulative windings
\(\sum_{i \le k} W_i\) return almost surely to zero (\(\sum_{i \ge 0} W_i = 0\)),
with negative cross-covariances \(-K P_i P_j < 0\) across distinct cycles
given by the bridge kernel.}
\label{fig:field-bridge}
\end{figure}

\begin{theorem}[Scaled-field response curves and joint magnetization--winding law]\label{thm:field}
For all sufficiently large \(s\) and every \(\beta, \tx > 0\) with
\(\beta \tx = s\):
\begin{enumerate}
  \item \emph{Exact fixed-field response curves.} For every fixed real
  \(c \in \R\), setting \(u = \abs{c}\rho\), one has along
  \(L = 2(n+2) \to \infty\),
  \begin{align}
    \widetilde R_0(s, \beta, c, L) &\to \ee^{u/2} J_0(u), \label{eq:field-R0} \\
    R_2(s, \beta, c, n) &\to K\,\frac{J_1(u) - J_2(u)}{J_0(u)}, \label{eq:field-R2} \\
    R_4(s, \beta, c, n) &\to 3 K^2\,\frac{J_2(u) - 2J_3(u) + J_4(u)}{J_0(u)}. \label{eq:field-R4}
  \end{align}

  \item \emph{Large-field asymptotics and zero-field fourth cumulant.} Taking
  \(n \to \infty\) first and then letting \(c \to +\infty\) yields
  \begin{equation}\label{eq:polarized-limits}
    \lim_{c \to +\infty} \lim_{n \to \infty} c\, R_2(s, \beta, c, n) = \frac{K}{\rho},
    \qquad
    \lim_{c \to +\infty} \lim_{n \to \infty} c^2\, R_4(s, \beta, c, n) = 6\left(\frac{K}{\rho}\right)^2.
  \end{equation}
  At zero field (\(c = 0\)), the fair-colored down-spin winding obeys
  \begin{equation}\label{eq:zero-cumulant}
    \begin{aligned}
      R_2(s, \beta, 0, n) &\to \frac{K}{6}, \qquad R_4(s, \beta, 0, n) \to \frac{K^2}{10}, \\
      R_4(s, \beta, 0, n) &- 3 R_2(s, \beta, 0, n)^2 \to \frac{K^2}{60} > 0.
    \end{aligned}
  \end{equation}
  In particular, since \(K > 0\), dividing the fourth and squared second limits
  in~\eqref{eq:zero-cumulant} yields the temperature- and stiffness-independent
  ratio \(R_4(s, \beta, 0, n)/R_2(s, \beta, 0, n)^2 \to 18/5\) (compared with
  \(3\) for a Gaussian), while~\eqref{eq:polarized-limits} gives the large-field
  ratio \(6\).

  \item \emph{Zero-field joint magnetization--winding law and tilted transforms.}
  Under the zero-field fair-colored two-color measure on \((w, b)\), the pair
  \(\bigl(\mathcal M(w, b), W_-(w, b)\bigr)\) converges weakly in \(\R^2\) as
  \(n \to \infty\) to the law of
  \begin{equation}\label{eq:joint-spin-limit}
    \Bigl(\rho\bigl(\half - r\bigr),\; \sqrt{K r (1 - r)}\,Z\Bigr),
    \qquad r \sim \Unif(0, 1),\ Z \sim \mathcal N(0, 1)\ \text{independent}.
  \end{equation}
  Furthermore, for every fixed \(c \in \R\), every continuous
  \(g : \R \to \C\), and every \(\theta \in \R\),
  \begin{align}
    \E_{L,s}\!\left[\E_b\!\left[g\bigl(\mathcal M(w, b)\bigr)\,\ee^{\ii \theta W_-(w, b)}\right]\right]
      &\to \int_0^1 g\bigl(\rho(\half - r)\bigr)\,\ee^{-\theta^2 K r(1-r)/2}\,\dd r, \label{eq:spin-trans} \\
    \frac{\E_{L,s}\!\left[\E_b\!\left[\ee^{c\,\mathcal M(w, b)} g\bigl(\mathcal M(w, b)\bigr)\,\ee^{\ii \theta W_-(w, b)}\right]\right]}{\widetilde R_0(s, \beta, c, L)}
      &\to \frac{\int_0^1 \ee^{c \rho(\half - r)} g\bigl(\rho(\half - r)\bigr)\,\ee^{-\theta^2 K r(1-r)/2}\,\dd r}{\ee^{\abs{c}\rho/2} J_0(\abs{c}\rho)}. \label{eq:tilted-trans}
  \end{align}
\end{enumerate}
\end{theorem}

Finally, we control the full all-cycle winding energy
\(T(w) = \sum_{C \in \mathcal C(\sigma_w)} w_C^2\) (summing over all cycles of
the history, including cycles outside the selected \(j\)-tuple) at prescribed
integer lengths \(k = (k_1, \dots, k_j)\). For \(y \in \mathcal U_j(\rho)\),
define the limiting conditional all-cycle winding energy by
\begin{equation}\label{eq:energy-limit-def}
  E_{K,\rho}(y) = K\left(1 - \sum_{a=1}^j \left(\frac{y_a}{\rho}\right)^2
    - \frac{\bigl(\rho - \sum_{a=1}^j y_a\bigr)^2}{3\rho^2}\right).
\end{equation}

\begin{theorem}[All-cycle winding energy and uniform second moment at prescribed lengths]\label{thm:squares}
For all sufficiently large \(s\), every fixed \(\beta, \tx > 0\) with
\(\beta \tx = s\), every fixed \(j \in \Nat\), and every compact set
\(Q \subset \mathcal U_j(\rho)\):
\begin{enumerate}
  \item \emph{Uniform local limit for the all-cycle winding energy.} Uniformly
  over all \(k \in \Nat^j\) with \(k/V \in Q\) as \(L = 2(n+2) \to \infty\),
  \begin{equation}\label{eq:squares-first}
    V^j \E_{L,s}\!\left[N_k(\sigma_w)\, T(w)\right]
      - d_2(\rho; k/V)\, E_{K,\rho}(k/V) \to 0.
  \end{equation}
  In particular, since \(d_2(\rho; y)\) is bounded away from zero on \(Q\),
  dividing by \(V^j D_{L,s}(k)\) gives
  \(\E_{L,s}[N_k(\sigma_w)\, T(w)] / D_{L,s}(k) - E_{K,\rho}(k/V) \to 0\)
  uniformly on \(Q\) (including equal-length tuples, and recovering
  \(E_{K,\rho}(\varnothing) = \tfrac{2}{3} K\) when \(j = 0\)).

  \item \emph{Uniform second-moment bound across every even box.} There exists
  a constant \(B = B(s, \beta, j, Q) \ge 0\) such that for every
  \(n \in \Nat\) (covering every even side length \(L_n = 2(n+2) \ge 4\)) and
  every \(k \in \Nat^j\) with \(k / V_n \in Q\),
  \begin{equation}\label{eq:squares-second}
    V_n^j \E_{L_n,s}\!\left[N_k(\sigma_w)\, T(w)^2\right] \le B.
  \end{equation}
\end{enumerate}
\end{theorem}

Figure~\ref{fig:field-bridge} illustrates the exact crossover curves of
Theorem~\ref{thm:field} alongside the \(\PD(2)\) zero-sum winding bridge of
Theorem~\ref{thm:hilbert}. Notice that Theorem~\ref{thm:squares}(2) establishes
a uniform finite upper bound across all even box sizes without asserting a
limiting value for \(V^j \E_{L,s}[N_k T^2]\) or uniformity over temperature
intervals; neither an explicit conditional second-moment limit nor conditional
short-cycle energy vanishing is stated as a separate formalized theorem in Lean
here (see Section~\ref{subsec:scope}).

\section{Polarized Winding Responses}\label{sec:polarized}

A central obstacle in establishing a Gaussian winding limit for random
interchange is ruling out macroscopic winding concentration on individual arcs
while proving that the total arc winding energy self-averages around \(K\). Our
strategy extracts both properties directly from ordered large-field bounds on
the second and fourth moments of the down-spin winding, taking \(L \to \infty\)
before \(c \to +\infty\), without assuming any \(\PD(2)\) limit or prior
existence of fixed-\(c\) thermodynamic limits.

\subsection{Coloring moment bounds}\label{subsec:coloring}

We first record two exact finite-volume identities on an arbitrary finite set
of cycle or arc windings \(u = (u_i)_{i \in \mathcal I}\) with
\(\sum_{i \in \mathcal I} u_i = 0\). Under independent fair binary coloring
\(b \in \{0, 1\}^{\mathcal I}\) with \(W_-(u, b) = \sum_{i : b_i = 1} u_i\),
expanding \(W_-^2\) and \(W_-^4\) and using \(\sum_i u_i = 0\) yields
\begin{equation}\label{eq:fair-identities}
  \E_b\bigl[W_-(u, b)^2\bigr] = \frac{1}{4}\sum_{i \in \mathcal I} u_i^2,
  \qquad
  \E_b\bigl[W_-(u, b)^4\bigr] = \frac{1}{16}\left(3\left(\sum_{i \in \mathcal I} u_i^2\right)^2
    - 2 \sum_{i \in \mathcal I} u_i^4\right).
\end{equation}
Similarly, conditioning on a fixed subset size \(\ell = \sum_i b_i \le \abs{\mathcal I}\)
and writing \(p_r = (\ell)_r / (\abs{\mathcal I})_r\) for the falling-factorial
sampling ratios (with the convention \(p_r = 0\) whenever \(r > \abs{\mathcal I}\))
yields the exact fourth-moment formula
\begin{equation}\label{eq:fixed-fourth}
  \E\bigl[W_-(u, b)^4 \mid \abs{b} = \ell\bigr]
    = (p_1 - 7p_2 + 12p_3 - 6p_4)\sum_{i \in \mathcal I} u_i^4
      + 3(p_2 - 2p_3 + p_4)\left(\sum_{i \in \mathcal I} u_i^2\right)^2.
\end{equation}
Independently of the fixed-cardinality formula, drawing a continuous minority
fraction \(r \in [0, 1]\) with density proportional to \(\ee^{-t r}\) and then
coloring coordinates i.i.d.\ \(\mathrm{Bernoulli}(r)\) defines the
Laplace-mixture moment test
\begin{equation}\label{eq:arc-mixture}
  \mathcal T_j(u; t) = \frac{1}{J_0(t)} \int_0^1 \ee^{-t r}\,\E_{b \sim \mathrm{Bern}(r)}\bigl[W_-(u, b)^j\bigr]\,\dd r.
\end{equation}

On the physical spin-\(1/2\) Heisenberg torus, controlling truncations in
reconnection arguments also requires uniform higher-moment bounds at arbitrary
nonnegative field \(c \ge 0\). Expressing the normalized exponential
generating function \(\E_{c}[\ee^{\pm \sqrt{\beta} W_-}]\) via a diamagnetic
comparison of seam-twisted partition functions bounds it above by \(\ee^s\);
applying the elementary inequality \(x^{2p} \le (2p)!(\ee^x + \ee^{-x})\)
gives \(\beta^p R_{2p}(s, \beta, c, n) \le 2(2p)!\,\ee^s\) for every
\(p \in \Nat\). Specializing to \(p = 4\) (\(2 \cdot 8! = 80640\)) yields
the explicit uniform eighth-moment bound
\begin{equation}\label{eq:tilted-eighth}
  \beta^4 R_8(s, \beta, c, n) \le 80640\,\ee^s
  \qquad \text{for all } s > 0,\ \beta > 0,\ c \ge 0,\ n \in \Nat,
\end{equation}
and specializing to \(p = 8\) likewise provides a uniform sixteenth-moment
bound \(\beta^8 R_{16}(s, \beta, c, n) \le 2\cdot 16!\,\ee^s\).

\subsection{Second response from \(\mathrm{SU}(2)\) multiplet recursion}\label{subsec:second-response}

The ordered large-field second response is proved unconditionally from the
upstream order and stiffness inputs alone, without assuming the existence of
fixed-\(c\) thermodynamic limits (which are established later in
Section~\ref{sec:spin-laws}).

\begin{proposition}[Ordered polarized second response]\label{prop:second-response}
For all sufficiently large \(s\) and every \(\beta, \tx > 0\) with
\(\beta \tx = s\), for every \(\varepsilon > 0\) there exists \(c_0 > 0\) such
that for every \(c \ge c_0\) there exists \(n_0(c, \varepsilon)\) with
\begin{equation}\label{eq:second-polar}
  \left\lvert c\, R_2(s, \beta, c, n) - \frac{K}{\rho} \right\rvert < \varepsilon
  \qquad \text{for all } n \ge n_0(c, \varepsilon).
\end{equation}
\end{proposition}

\begin{proof}[Proof outline]
Decompose the Hilbert space into total-spin multiplets of Casimir eigenvalue
\(J(J + 1)\) and magnetic quantum number \(q \in \{-J, -J+1, \dots, J\}\),
working at unit inverse temperature and exchange coupling \(s\) (where the
longitudinal Pauli-twist response satisfies
\(R_z(L; 1, s, c) = 4\beta R_2(s, \beta, c, n)\), while in physical parameters
\(R_z(L; \beta, \tx, c) = 4 R_2(s, \beta, c, n)\)). With total zero-field
partition function \(Z_0\), define the unit-temperature \((J, q)\)-sector
weight \(p_{Jq} = Z_{Jq}(0)/Z_0\) and sector twist stress
\(k_\alpha(J, q) = -L^{-1} \operatorname{Re}\bigl(Z_{\alpha,Jq}''(0)\bigr)/Z_0\)
for \(\alpha \in \{x, y, z\}\), so that on every occupied sector the
conditional curvature is \(\kappa_\alpha(J, q) = k_\alpha(J, q)/p_{Jq} = -L^{-1} \operatorname{Re}\bigl(Z_{\alpha,Jq}''(0)/Z_{Jq}(0)\bigr)\),
the highest-weight curvature is \(\kappa_{\mathrm{hi}}(J) = \kappa_z(J, J)\),
and \(B_L(s) = \sum_J (2J + 1)\, k_z(J, J)\). By \(\mathrm{SU}(2)\)
rotational symmetry, the three-axis combination
\(\kappa_S(J) = \kappa_z(J, q) + 2\kappa_y(J, q)\) is independent of \(q\)
throughout each \(J\)-multiplet. Setting
\(\Delta(J) = \kappa_S(J) - 3\kappa_{\mathrm{hi}}(J)\), the \(\mathrm{SU}(2)\)
ladder algebra yields for every \((J, q)\) (including \(J = 0\) and
\(J = 1/2\), avoiding division by zero) the exact polynomial identity
\begin{equation}\label{eq:multiplet-id}
  J(2J - 1)\bigl(\kappa_z(J, q) - \kappa_{\mathrm{hi}}(J)\bigr)
    = (J^2 - q^2)\,\Delta(J).
\end{equation}
Let \(\langle \cdot \rangle_c\) denote expectation over \((J, q)\) with
weight proportional to \(p_{Jq}\,\ee^{c q / V}\) (so that
\(\langle \kappa_z \rangle_c = R_z(L; 1, s, c) = 4\beta R_2(s, \beta, c, n)\)),
and set \(z = \ee^{-c/V}\). Summing~\eqref{eq:multiplet-id}
by parts over \(q \in \{-J, \dots, J\}\) within each multiplet yields the
exact volume-normalized expectation identity
\begin{equation}\label{eq:weighted-multiplet}
  (1 - z)\,V\left\langle \frac{J}{V}\left(\frac{2J}{V} - \frac{1}{V}\right)
    \bigl(\kappa_z - \kappa_{\mathrm{hi}}\bigr)\right\rangle_c
  = (1 + z)\left\langle \frac{q}{V}\,\Delta\right\rangle_c
    - (1 - z)\left\langle \frac{J}{V}\,\Delta\right\rangle_c.
\end{equation}
As \(n \to \infty\) at fixed \(c > 0\), one has \((1 - z) V \to c\),
\(1 + z \to 2\), and \(1 - z \to 0\). The signed curvature-weighted remainder
splits into a coefficient-substitution error that vanishes as \(n \to \infty\)
at each fixed \(c > 0\) (using exponential concentration of \(J/V\) around
\(m(s) = \rho/2\) together with uniform curvature bounds on exceptional
\(J\)-shells) and an \(O_s(c^{-1})\) error from replacing the magnetic quantum
number \(q/V\) by the radius \(J/V\) (bounded explicitly by \(6(60s + 2)/c\)
in the weighted-sum normalization). Together with the vanishing highest-weight
contribution \(B_L(s) \to 0\) and \(\langle \kappa_S \rangle_c \to 2\beta K\),
sending \(n \to \infty\) first and then \(c \to +\infty\) forces
\(c\, R_z(L; 1, s, c) \to (2 m(s) \cdot 2\beta K)/(2 m(s)^2) = 2\beta K / m(s)\).
Dividing by \(4\beta\) yields
\(c\, R_2(s, \beta, c, n) \to (2\beta K / m(s))/(4\beta) = K / (2m(s)) = K/\rho\)
in the ordered sense of~\eqref{eq:second-polar}.
\end{proof}

\subsection{Fourth response via sparse-exposure determinant differentiation}\label{subsec:fourth-response}

Upgrading from second order to fourth order is the deepest analytic input of
the entire bridge argument.

\begin{proposition}[Ordered polarized fourth response]\label{prop:fourth-response}
For all sufficiently large \(s\) and every \(\beta, \tx > 0\) with
\(\beta \tx = s\), for every \(\varepsilon > 0\) there exists \(c_0 > 0\) such
that for every \(c \ge c_0\) there exists \(n_0(c, \varepsilon)\) with
\begin{equation}\label{eq:fourth-polar}
  \left\lvert c^2\, R_4(s, \beta, c, n) - 6\left(\frac{K}{\rho}\right)^2 \right\rvert < \varepsilon
  \qquad \text{for all } n \ge n_0(c, \varepsilon).
\end{equation}
\end{proposition}

\begin{proof}[Proof outline]
We outline the four linked stages establishing~\eqref{eq:fourth-polar}.
\begin{enumerate}
  \item \emph{Sparse exposure law, cutoff determinant jets, and good event.}
  On a refined discrete time mesh, write \(z = \ee^{-c/V}\), \(q = 1 - z\), and
  \(v = \sqrt{q}\). Sample an old mesh realization together with an exposed
  closed union of cycles \(B\) and an interior closed subset \(D \subseteq B\)
  under the dilute-pin exposure law obtained by multiplying the mesh weight by
  the tilted cycle factor \(z^{\abs{B}} \prod_{C \subseteq H} (1 - z^{\abs{C}})\),
  where \(H = B^c\) is the unexposed hole set. Let \(S_B\) and \(S_D\) denote
  the lifted spatial displacement sums on \(B\) and \(D\) (scaled from integer
  seam crossings by the side length \(L\)). Fixing all swap attempts that touch
  the tracked exposed set and independently resampling all remaining swap
  attempts with their original Bernoulli probabilities defines a conditional
  refreshed permutation \(\sigma\) with one-period lifted site displacements
  \(D_i\) and exponentially tilted transition matrix
  \(X_y(i, j) = \E_{\mathrm{ref}}[\ee^{y D_i} \ind_{\{\sigma(i) = j\}}]\)
  (\(y \in \R\)). With \(P_H\) denoting diagonal coordinate projection onto
  \(H\), set \(A(y) = P_H X_y\), \(U = A(0)\), and define the normalized
  determinant ratio
  \begin{equation}\label{eq:det-ratio-F}
    F_B(y) = \frac{\det\bigl(I - z\, A(y)\bigr)}{\det\bigl(I - z\, U\bigr)}.
  \end{equation}
  Differentiating \(F_B(y)\) alone at \(y = 0\) produces the raw scaled
  determinant derivatives \(d_j = v^j F_B^{(j)}(0)\) (\(j = 1, 2, 3, 4\)),
  which combine with \(X = v(S_B - S_D)\) when expanding
  \(\ee^{y(S_B - S_D)} F_B(y)\) through fourth order. Write \(x = \abs{B}/V\),
  choose \(i \in \Nat\) with \(2^{80+8i} \le s \le 2^{88+8i}\), set
  \(r_{\mathrm{small}} = 2^{-6i}\) and \(\delta = 4 r_{\mathrm{small}}\), and
  introduce a smooth exposure cutoff \(0 \le f \le 1\) satisfying
  \(f|_{[0,\delta]} = 1\) and \(f|_{[2\delta,\infty)} = 0\). Taking an initial
  time window of length \(s/k \in [\tau_i, 2\tau_i]\) with
  \(\tau_i = 2^{-108i}/128\), define the return set \(C \subseteq H\) as the
  images of unexposed sites anchored inside safe local balls of radius \(41\)
  containing at most \(5\) exposed sites, and let \(\mathcal G\) be the good
  event on which \(\abs{C}/V\) satisfies a uniform positive lower bound,
  displacements are moderately bounded, and two-sided local return-time and
  heat-kernel bounds hold on \(C\). Define the truncated determinant derivatives
  \(\widehat d_j = \ind_{\mathcal G} f(\abs{B}/V)\, d_j\). The exposure
  truncation is governed by two overlapping probability estimates:
  \(\Prob(x > \delta) \le 2^{-\lfloor c r_{\mathrm{small}} / 128 \rfloor}\)
  (for sufficiently large \(c\), then large volume and fine mesh) and
  (i)~rare-event decay \(V^{16} \Prob(\mathcal G^c \cap \{x < 2\delta\}) \to 0\).
  Together with (ii)~uniform positivity of the effective return mass \(R\) on
  \(\mathcal G\) and vanishing bounds on the four jet residuals
  \begin{equation}\label{eq:four-residuals}
    R d_1 - \frac{v\, S_B}{q V},
    \qquad
    z \mathcal R - R(2 d_1^2 - d_2),
    \qquad
    d_3,
    \qquad
    d_4,
  \end{equation}
  (iii)~\(L^2\) concentration of \(R\) around \(\abs{H}/V\) on \(\mathcal G\),
  and (iv)~\(L^2\) concentration of the refreshed Schur-complement response
  \(\mathcal R\) around \(\beta K\) on \(\mathcal G\), these controls yield
  unconditional \(L^p\) limits for the truncated jets \(\widehat d_j\).

  \item \emph{Mean-square concentration of the refreshed response \(\mathcal R\).}
  In terms of \(A(y) = P_H X_y\) and \(U = A(0)\), define the drift vectors
  \(d = A'(0)\ind_H\) and \(r = A'(0)^{\mathsf T}\ind_H\) and the bare
  second-derivative scalar \(\mathcal W = \tfrac{1}{2}\ind_H^{\mathsf T} A''(0)\ind_H\);
  the physical refreshed response is the Schur-complement combination
  \(\mathcal R = \frac{2}{V}\bigl(\mathcal W + z\, r^{\mathsf T}(I - zU)^{-1} d\bigr)\).
  Condition (iv) is established by testing against centered indicators
  \(\ind_E - \Prob(E)\) of events \(E\) depending jointly on the prior clock
  and the exposed set \(B\): harmonic-corrector uniqueness
  (extending~\cite{MisakiDyson}), convergence of event-weighted functionals,
  and an alternating-model covariance comparison force the limiting covariance
  of \(\mathcal R\) with every such indicator to vanish along even tori,
  giving \(L^1\) convergence of \(\mathcal R\) to \(\beta K\) on good samples.
  A dyadic threshold decomposition whose square tail decays as
  \(2^{47} C_0^2 (1/16)^j\) (for a uniform tail constant \(C_0 > 0\)) upgrades
  this to \(L^2\) convergence.

  \item \emph{Effective return mass saturation.} For the return set
  \(C \subseteq H\) of size \(N = \abs{C}\) (with \(\abs{C}/V\) uniformly
  bounded below on \(\mathcal G\)) under the refreshed kernel \(U\), the
  effective mass is
  \(R = N^2 / \bigl(q V \sum_{i,j \in C} (I - z U)^{-1}_{ij}\bigr)\).
  Conservation of counting measure on \(H\) and \(L^2\) contractivity of \(U\)
  yield the deterministic sandwich \(N/V \le R \le \abs{H}/V\). Combining this
  upper bound with the signed second-order truncation identity, the already
  established second response (Proposition~\ref{prop:second-response}), and
  \(L^2\) concentration of both \(\mathcal R\) and \(\abs{H}/V \to \rho\)
  forces \(R - \abs{H}/V \to 0\) in \(L^2\), resolving condition (iii) without
  requiring higher return-time moments.

  \item \emph{Determinant jets and derivation of the factor \(6\).} On the
  invertible matrix \(M = I - H_U\) (\(H_U = z U\)), let \(P\) project onto
  the return set \(C\), let \(E\) be the rank-one orthogonal projection onto
  constants on \(C\), set the comparison scale
  \(a(L) = 2^{\lfloor (\log_2 L)/100000 \rfloor}\) and resolvent pinning
  parameter \(\eta_L = \max(10^6, a(L))^{-195500}\), and write
  \(W = (M + \eta_L E)^{-1}\), \(G = (M + \eta_L P)^{-1}\), and
  \(Z = \eta_L(P - E)\). Given a \(v\)-scaled tangent perturbation \(H_U'\) and
  \(G' = G H_U' G\), the finite-matrix resolvent identity
  \begin{equation}\label{eq:resolvent-split}
    \Tr(W H_U') = \Tr(G H_U') + \Tr(Z G') + \Tr(Z W Z G')
  \end{equation}
  decouples the uniform mode from the pinned resolvent \(G\). With displacement
  tilt \(t = a(L)/L\), applying Jacobi's formula across positive
  and negative tilts, bounding closed-loop coefficients via
  \((2v/t)^n \ee^{-t L/2}\) together with the three-dimensional heat-kernel
  Hilbert--Schmidt norm on \(C\) and two-sided local return-time bounds shows
  that for sufficiently large fixed \(c\), sufficiently large volume \(V\)
  (with \(a(L) \ge 10^6\) and the required scale conditions), and sufficiently
  fine mesh, on the good event \(\mathcal G\) each of the four residuals
  in~\eqref{eq:four-residuals} is bounded in absolute value by \(a(L)^{-1000}\).

  Finally, set \(X = v(S_B - S_D)\) (untruncated) and \(a_* = \beta K / \rho\).
  In the first-order residual, the independent mesh fourth-moment bound
  \(\E[(v S_B/(qV))^4] \le 16\, m_4^{\mathrm{mesh}} / (qV)^2\) (where
  \(m_4^{\mathrm{mesh}}\) is the normalized fourth mesh winding moment) avoids
  circularity. Combining the four residual bounds on \(\mathcal G\) with
  conditions (i)--(iv) yields unconditional convergence of the truncated
  derivatives: \(\widehat d_1 \to 0\) in \(L^4\), \(\widehat d_2 \to -a_*\) in
  \(L^2\), \(\widehat d_3 \to 0\) in \(L^2\), and \(\widehat d_4 \to 0\) in
  \(L^1\). Substituting the truncated jets into the fourth-order differentiated
  exchange identity gives
  \[
    \E\bigl[X^4 + 4 X^3 \widehat d_1 + 6 X^2 \widehat d_2
      + 4 X \widehat d_3 + \widehat d_4\bigr] = o(1),
  \]
  with total truncation error controlled up to constants by the sum of
  \(c^2\sqrt{\Prob(x > \delta)}\) and
  \(\sqrt{\ee^c V^{16}\Prob(\mathcal G^c, x < 2\delta)}\).
  Writing \(M = \E[X^4]\) and \(S = \E[X^2]\), H\"older's inequality yields
  \(\abs{M - 6 a_* S} \le o(1)(1 + M)\). Absorbing the \(o(1) M\) error and
  passing along the ordered limits (mesh refinement first, yielding
  \(S = (qV)\beta R_2\) and \(M = (qV)^2 \beta^2 R_4\), then volume
  \(n \to \infty\) with \(qV/c \to 1\), and finally large field \(c \to +\infty\))
  with \(S \to a_*\) from Proposition~\ref{prop:second-response} forces
  \(M \to 6 a_*^2\) and hence~\eqref{eq:fourth-polar}.
  \qedhere
\end{enumerate}
\end{proof}

\subsection{Arc self-averaging}\label{subsec:arc-self-avg}

Propositions~\ref{prop:second-response} and~\ref{prop:fourth-response} combine
into a purely probabilistic self-averaging criterion for any family of centered
arc-winding laws matching the physical responses.

\begin{proposition}[Vanishing fourth arc sum and energy concentration]\label{prop:physical-arcs}
Suppose \(\rho > 0\), \(K \in \R\), and the physical responses satisfy both
ordered bounds~\eqref{eq:second-polar} and~\eqref{eq:fourth-polar}. Let
\((n_i)\) be a diverging sequence and let \((\lambda_i)\) be a sequence of
probability laws on finite centered arc vectors \(u \in \R^{k_i}\)
(\(\sum_a u_a = 0\) almost surely,
\(\E_{\lambda_i}[(\sum_a u_a^2)^2] < \infty\), with convention
\(\max_{\varnothing} u_a^4 = 0\)) that asymptotically match the physical
second and fourth responses: for each \(j \in \{2, 4\}\) and all sufficiently
large \(c\),
\(\E_{\lambda_i}[\mathcal T_j(u; c\rho)] - R_j(s, \beta, c, n_i) \to 0\). Then
\begin{equation}\label{eq:arc-self-avg}
  \E_{\lambda_i}\!\left[\sum_a u_a^4\right] \to 0,
  \qquad
  \E_{\lambda_i}\!\left[\max_a u_a^4\right] \to 0,
  \qquad
  \E_{\lambda_i}\!\left[\left(\sum_a u_a^2 - K\right)^2\right] \to 0.
\end{equation}
\end{proposition}

\begin{proof}[Proof outline]
Set \(A_i = \E_{\lambda_i}[\sum_a u_a^2]\),
\(B_i = \E_{\lambda_i}[\sum_a u_a^4]\), and
\(A_{2,i} = \E_{\lambda_i}[(\sum_a u_a^2)^2]\). By~\eqref{eq:arc-mixture} and
the Bernoulli fourth-moment expansion for centered vectors \(\sum_a u_a = 0\),
integrating \(r(1 - r)\) and \(r^2(1 - r)^2\) against \(\ee^{-t r}/J_0(t)\)
gives, at \(t = c\rho\),
\begin{align*}
  \mathcal T_2(u; t) &= \frac{J_1(t) - J_2(t)}{J_0(t)} \sum_a u_a^2, \\
  \mathcal T_4(u; t) &= \frac{J_1(t) - 7J_2(t) + 12J_3(t) - 6J_4(t)}{J_0(t)} \sum_a u_a^4
    + 3\,\frac{J_2(t) - 2J_3(t) + J_4(t)}{J_0(t)} \left(\sum_a u_a^2\right)^2.
\end{align*}
As \(t \to +\infty\), the coefficient of \(\sum u_a^4\) decays as \(t^{-1}\),
whereas the coefficient of \((\sum u_a^2)^2\) decays as \(6 t^{-2}\). From
\eqref{eq:second-polar}, \(A_i \to K\). Because both terms in
\(\E_{\lambda_i}[\mathcal T_4(u; t)]\) are nonnegative for large \(t\),
matching \(t^2 \E_{\lambda_i}[\mathcal T_4(u; t)]\) against
\eqref{eq:fourth-polar} first forces \(B_i \to 0\) (since any positive
\(\limsup_i B_i\) would cause \(t^2 \cdot t^{-1} B_i\) to blow up as
\(t \to +\infty\)). Once \(B_i \to 0\) is established, dropping the
vanishing \(B_i\) term at each fixed large \(c\) forces \(A_{2,i} \to K^2\).
Consequently,
\[
  \E_{\lambda_i}\!\left[\left(\sum_a u_a^2 - K\right)^2\right]
    = A_{2,i} - 2K A_i + K^2 \longrightarrow K^2 - 2K^2 + K^2 = 0,
\]
and \(\max_a u_a^4 \le \sum_a u_a^4\) yields the middle limit
in~\eqref{eq:arc-self-avg}.
\end{proof}

\section{The All-Rank Gaussian Winding Bridge}\label{sec:bridge}

With arc self-averaging established in Proposition~\ref{prop:physical-arcs}, we
transfer finite \(\mathrm{Ewens}(2)\) reconnections~\cite{Ewens1972,Kingman1977}
onto physical two-color histories, deduce finite-rank joint weak convergence,
construct the infinite Gaussian bridge kernel with almost-sure zero total
winding, and upgrade to all-rank convergence in
\(\ell^2(\Nat) \times \ell^2(\Nat)\).

\subsection{Short-time local reconnections}\label{subsec:reconnection}

Fix any target capture level \(0 \le a < \rho = 2m(s)\). Because the zero-field
magnetization density \(\mathcal M\) converges in law to \(\Unif[-m(s), m(s)]\),
weighting by the \(q_{\mathrm{up}}\)-th power of the up-spin fraction biases
\(2\mathcal M\) strictly above \(a\) for a finite integer \(q_{\mathrm{up}}\).
Using the centered box-concentration bounds of~\cite{MisakiDyson} and Jensen's
inequality transfers this positive margin to local configurations: for every
sufficiently large even side length \(L\), there exists a nonempty set
\(P \subset \Lambda_L\) of \(k = \abs{P} \le R^3\) distinct sites (in general
distinct from \(q_{\mathrm{up}}\)) contained inside a cube of fixed side
length \(R\) (independent of \(L\)) such that every translate \(P + x\) has
strictly positive conditional magnetization score
\begin{equation}\label{eq:tag-score}
  \E_{L,s}\!\left[2^{-h(w, P+x)} \left(\sum_{C \cap (P+x) \ne \varnothing} y_C - a\right)\right] > 0,
\end{equation}
where \(h(w, P+x)\) counts the distinct cycles of \(\sigma_w\) meeting
\(P + x\). Crucially, the factor \(2^{-h(w, P+x)}\) is precisely the
probability that all cycles hitting \(P + x\) receive color up, so the average
over \(P + x\) isolates the total macroscopic mass captured by the tag set.

Given a fixed finite permutation \(\pi\) of the tag set \(P\), realize \(\pi\)
by a fixed finite sequence \(v = (e_1, \dots, e_r)\) of seam-free
nearest-neighbor swaps contained inside the bounded cube around \(P\) (avoiding
the periodic seam for all sufficiently large \(L\)). To insert \(v\) at the
start of the exchange record without distorting the physical two-color measure,
discretize the time interval \([0, s]\) into \(q\) blocks subdivided into \(m\)
fine ticks each, with \(r \le q\), \(q, m > 0\), and independent Bernoulli bond
probability \(p = s/(q m) \in [0, 1]\) per tick, weighted by
\(2^{\abs{\mathcal C}}\) on the terminal permutation. Let \(\mathcal B_v\) be
the event that during the first \(r\) blocks, bond \(e_j\) fires at least once
in block \(j\) for each \(1 \le j \le r\). Dividing by the multiplicity of
valid firing times yields an exact counting representation: on the
high-probability event that no bond incident to \(v\) fires elsewhere in the
first \(r\) blocks, the forced swaps commute with all preceding exchanges in
both endpoint permutation and sitewise seam displacements, and can be slid to
time zero. Writing
\(\Delta\mathcal C(\sigma, \pi) = \abs{\mathcal C(\sigma\pi)} - \abs{\mathcal C(\sigma)}\),
because at most \(12r\) neighboring bonds are inspected and each extra firing
at most doubles the cycle weight, every bounded observable \(F\) depending only
on the terminal permutation and endpoint seam displacements with
\(\norm{F}_\infty \le B\) obeys the uniform insertion error bound
\begin{equation}\label{eq:beacon-bound}
  \left\lvert \E_{\text{mesh}}\!\left[2^{\Delta\mathcal C}\, F \circ \mathrm{ins}_v\right]
    - \left(\frac{q}{s}\right)^r \E_{\text{mesh}}\!\left[\ind_{\mathcal B_v}\, F\right] \right\rvert
  \le \frac{48 \cdot 2^r r^2 s}{q}\, B,
\end{equation}
uniformly in both the torus side length \(L\) and the tick refinement \(m\).

Letting the tick refinement \(m \to \infty\) at fixed \(L\) recovers the
continuous-time physical clock law \(\Prob_{L,s}\) uniformly over all such
bounded endpoint-displacement observables (using convergence of the discrete
minorant to \(\pi_s(w)\) and the partition-function limit
from~\cite{MisakiDyson}). Next, averaging the anchor \(x\) uniformly over a
large cube of side \(b + 1\) turns the empirical frequency fluctuation of
\(\mathcal B_{v + x}\) into a centered local cylinder observable of the
zero-field clock law. By sublattice ergodicity of the infinite-volume clock
measure~\cite{MisakiDyson}, choosing \(q\) large first, then \(b\) large, and
finally \(L\) and \(m\) large drives the centered comparison error to zero
simultaneously across all permutations of \(P\) without needing to evaluate
the infinite-volume event probability explicitly.

\subsection{Finite-rank conditional Gaussian convergence}\label{subsec:finite-rank}

Applying the uniform insertion comparison of Subsection~\ref{subsec:reconnection}
to a finite trial sampling both the anchor translate \(x\) and the tag-closing
swaps, reweighting the joint law of history and anchor by \(2^{-h}\) (where
\(h = h(w, P+x)\) is the number of distinct cycles touched by \(P + x\)) and
normalizing, splits the captured macroscopic cycles into \(k = \abs{P}\) arcs.
If \(\alpha\) denotes the pre-reconnection tag successor permutation on \(P\),
inserting \(\alpha^{-1}\pi\) realizes the refreshed cycle permutation \(\pi\)
drawn independently from \(\mathrm{Ewens}(2)\) on \(k\) tags (carrying
probability mass \(\Prob(\pi) = 2^{\abs{\mathcal C(\pi)}}/(k+1)!\), invariant
under conjugation by relabelings and having cycle-fraction limit
\(\PD(2)\)~\cite{Ewens1972,Kingman1977}).

To pass from the reconnected arcs to the physical joint characteristic function
on any finite rank set \(S \subset \Nat\), we clip the eighth-moment weight
\(D = 1 + \E_b[W_-^8]\) at a threshold \(H\) chosen after fixing the tag count
\(k\). Because \(D^2 \le 2 + 2\E_b[W_-^{16}]\), the uniform sixteenth-moment
bound \(\beta^8 R_{16}(s, \beta, c, n) \le 2\cdot 16!\,\ee^s\) (from the
\(p = 8\) case of Section~\ref{subsec:coloring}) controls the overflow
probability at \(O(H^{-2})\) and the resulting truncation and recovery
integral error at \(O(H^{-1})\), while the finite-volume equal-length
tie-breaking error is bounded by twice the probability of a tie affecting the
protected ranks, which vanishes because \(\PD(2)\) has almost surely distinct,
strictly positive entries.

Because the raw captured arc windings \(v_1, \dots, v_k\) need not sum to zero
(their imbalance \(U = \sum_{a=1}^k v_a\) is compensated by the unseen cycles
outside \(P + x\)), we center them by setting \(u_a = v_a - U / k\). Let
\(M_{\mathrm{cap}}\) be the captured mass, \(a_a\) the captured arc lengths,
and \(b_i, w_i\) the unseen cycle lengths and windings. Averaging over an
independent \(\mathrm{Ewens}(2)\) reconnection permutation \(\pi\) of the
captured arcs followed by independent fair binary coloring \(b\) of the
resulting cycles (equivalently integrating \(r \sim \Unif(0, 1)\) with
conditionally independent \(\mathrm{Bernoulli}(r)\) coloring of the captured
arcs and independent fair coloring of the unseen cycles) yields the exact
reconnected variance identity
\(12\E_{\pi,b}[\mathcal M^2] = M_{\mathrm{cap}}^2 + 2\sum_a a_a^2 + 3\sum_i b_i^2\).
Combining this identity with the large-field second response
(Proposition~\ref{prop:second-response})
to control the unseen winding terms produces increasingly accurate finite trial
batches satisfying
\begin{equation}\label{eq:batch-approx}
  \E\!\left[(M_{\mathrm{cap}} - \rho)^2 + \sum_a a_a^2 + \sum_i b_i^2
    + U^2 + \sum_i w_i^2\right] \longrightarrow 0
\end{equation}
and matching the normalized field responses \(R_2, R_4\) at every sufficiently
large fixed \(c\). Proposition~\ref{prop:physical-arcs} then applies directly
to the centered arc vectors \(u\), yielding \(\sum_a u_a^4 \to 0\) in \(L^1\),
\(\max_a u_a^4 \to 0\) in \(L^1\), and \(\sum_a u_a^2 \to K\) in \(L^2\).
Combining these with~\eqref{eq:batch-approx} allows an independent paintbox
Lindeberg central limit theorem to identify the conditional characteristic
function of \((W_i)_{i \in S}\) given \(P\) as
\begin{equation}\label{eq:cond-char}
  \exp\!\left(-\frac{1}{2} \sum_{i,j \in S} \theta_i \Gamma_K(P)_{ij} \theta_j\right)
    = \exp\!\left(-\frac{K}{2}\left(\sum_{i \in S} P_i \theta_i^2
      - \left(\sum_{i \in S} P_i \theta_i\right)^2\right)\right).
\end{equation}
By L\'evy's continuity theorem, this proves Theorem~\ref{thm:hilbert}(1): for
every finite rank set \(S \subset \Nat\), the joint law of
\(((Y_i(w))_{i \in S}, (W^{\mathrm{rk}}_i(w))_{i \in S})\) converges weakly to
the pushforward of \(\PD(2) \otimes \nu_{K,S}\) under
\((P, W) \mapsto ((\rho P_i)_{i \in S}, (W_i)_{i \in S})\).

\subsection{Projective zero-sum bridge in \(\ell^2 \times \ell^2\)}\label{subsec:hilbert-proof}

We now complete the proof of Theorem~\ref{thm:hilbert}(2)--(3).

\begin{lemma}[Projective kernel and almost-sure zero winding]\label{lem:projective-zero}
For every \(K \ge 0\), the finite-dimensional Gaussian kernels
\(\nu_{K,S}(v, \cdot)\) form a consistent projective family on \(\R^\Nat\) and
define a Markov kernel \(\nu_K : \Delta_\downarrow \to \mathcal P(\R^\Nat)\)
whose finite-set restrictions equal \(\nu_{K,S}\) and whose pairwise second
moments equal \(\Gamma_K(v)_{ij}\). Moreover, for \(\PD(2)\)-almost every
\(P \in \Delta_\downarrow\),
\begin{equation}\label{eq:ae-abs-zero}
  \nu_K\!\left(P,\; \left\{W \in \R^\Nat : \sum_{i=0}^\infty \abs{W_i} < \infty
    \text{ and } \sum_{i=0}^\infty W_i = 0\right\}\right) = 1.
\end{equation}
\end{lemma}

\begin{proof}[Proof outline]
Consistency of \(\nu_{K,T}\) under coordinate projection to \(S \subseteq T\)
follows directly from the covariance identity~\eqref{eq:bridge-cov}, yielding
the Kolmogorov projective limit \(\nu_K(v, \cdot)\) and its measurability in
\(v\) via cylinder sets. Under \(\mathrm{GEM}(2)\), the \(n\)-th stick
remainder \(R_n = \prod_{r=0}^{n-1} (1 - U_r)\) satisfies
\(\E[R_n] = (2/3)^n\) because \(\E[1 - U_r] = 2/3\) for \(\mathrm{Beta}(1, 2)\).
Hence \(\E[\sum_{n \ge 0} \sqrt{G_n}] \le \sum_{n \ge 0} \E[\sqrt{R_n}] \le \sum_{n \ge 0} (2/3)^{n/2} < \infty\),
so \(\sum_{i \ge 0} \sqrt{P_i} < \infty\) for \(\PD(2)\)-almost every \(P\)
(rearrangement preserves the sum of square roots). For any \(P\) with
\(\sum_i P_i = 1\) and \(\sum_i \sqrt{P_i} < \infty\), Tonelli's theorem and
Cauchy--Schwarz (\(\int \abs{W_i}\,\dd\nu_K \le (\int W_i^2\,\dd\nu_K)^{1/2} \le \sqrt{K P_i}\))
give
\[
  \int \sum_{i=0}^\infty \abs{W_i}\,\nu_K(P, \dd W)
    \le \sqrt{K} \sum_{i=0}^\infty \sqrt{P_i} < \infty,
\]
so \(\sum_{i=0}^\infty \abs{W_i} < \infty\) holds \(\nu_K(P, \cdot)\)-almost
surely, and the partial sums \(S_N(W) = \sum_{i=0}^{N-1} W_i\) converge almost
surely (and in measure) to the unconditional sum \(\sum_{i=0}^\infty W_i\). On
the other hand, writing \(p_N = \sum_{i=0}^{N-1} P_i \to 1\), direct
computation from~\eqref{eq:bridge-cov} gives
\begin{equation}\label{eq:partial-sum-L2}
  \int S_N(W)^2\,\nu_K(P, \dd W) = K\bigl(p_N - p_N^2\bigr) \longrightarrow 0
  \qquad (N \to \infty),
\end{equation}
so \(S_N \to 0\) in \(L^2\) and hence in measure. Uniqueness of limits in
measure forces \(\sum_{i=0}^\infty W_i = 0\) almost surely.
\end{proof}

To upgrade from finite-rank weak convergence to the Hilbert product space
\(\ell^2(\Nat) \times \ell^2(\Nat)\), let \(\Pi_k\) project a sequence onto
its first \(k\) coordinates and retain the tail norm squared on ranks
\(i \ge k\). On the length side, because \(Y_i(w)\) is nonincreasing with
\(\sum_{i \ge 0} Y_i(w) = 1\), every realization satisfies the deterministic
tail bound
\begin{equation}\label{eq:length-l2-tail}
  \sum_{i \ge k} Y_i(w)^2 \le Y_k(w) \sum_{i \ge k} Y_i(w) \le \frac{1}{k + 1}.
\end{equation}
On the winding side, the expected total winding energy satisfies
\(\E_{L,s}[\sum_{i \ge 0} (W^{\mathrm{rk}}_i)^2] = A_L \to \tfrac{2}{3} K\).
Meanwhile, under \(\PD(2)\),
\(\int \sum_{i \ge 0} K P_i (1 - P_i)\,\dd\PD(2)(P) = K(1 - \tfrac{1}{3}) = \tfrac{2}{3} K\).
Since each individual rank variance \(\E_{L,s}[(W^{\mathrm{rk}}_i)^2]\)
converges to \(K \int P_i(1 - P_i)\,\dd\PD(2)(P)\) (proved via uniform
integrability of the quadratic products from~\eqref{eq:tilted-eighth} and
Theorem~\ref{thm:hilbert}(1)), subtracting the first \(k\) ranks yields
vanishing iterated tail winding energy:
\begin{equation}\label{eq:wind-l2-tail}
  \lim_{k \to \infty} \limsup_{n \to \infty}
    \E_{L,s}\!\left[\sum_{i \ge k} \bigl(W^{\mathrm{rk}}_i(w)\bigr)^2\right] = 0.
\end{equation}
Combining~\eqref{eq:length-l2-tail} and~\eqref{eq:wind-l2-tail} with
Theorem~\ref{thm:hilbert}(1) for bounded Lipschitz test functions establishes
weak convergence of \((Y(w), W^{\mathrm{rk}}(w))\) to \(\mu_{\rho, K}\) in
\(\ell^2(\Nat) \times \ell^2(\Nat)\), as well as the continuous trace identity
\(\E_{L,s}[\varphi(Y)\, T(w)] \to K\int \varphi(\rho P)\sum_i P_i(1-P_i)\,\dd\PD(2)(P)\).
Finally, the unconditional total-winding exponential tail bound established in
Section~\ref{sec:local} (Lemma~\ref{lem:wind-exp} below),
\(\sup_{n \ge n_0} \E_{L,s}[\exp(R \norm{W^{\mathrm{rk}}(w)}_2)] < \infty\)
for every \(R \ge 0\), supplies uniform integrability for every continuous
\(f : \ell^2 \times \ell^2 \to \R\) obeying
\(\abs{f(y, w)} \le C \exp(R \norm{w}_2)\) on \(\norm{y}_2 \le 1\), completing
Theorem~\ref{thm:hilbert}(3).

\section{Exact Integer-Length Local Limits}\label{sec:local}

Weak convergence of ranked cycle fractions (Theorem~\ref{thm:hilbert}) does not
by itself resolve counts of cycles having prescribed exact integer lengths
\(k = (k_1, \dots, k_j) \in \Nat^j\), nor does it immediately yield discrete
partial derivatives with respect to integer lengths or control the total
all-cycle winding energy \(T(w)\) conditioned on prescribed lengths. To pass
from macroscopic intervals to individual integers inside the open simplex
\(\mathcal U_j(\rho)\), we carry out discrete Fourier inversion on the
\(j\)-dimensional length lattice \(\Z_V^j\), combine it with complex-angle
interpolation across a compact set \(T \subset \C^j\), and introduce fair-sign
majorants with six-block magnetic damping for the all-cycle energy.

\subsection{Discrete Fourier inversion on the length lattice}\label{subsec:fourier-counts}

Fix \(j \in \Nat\) and a compact interior set \(Q \subset \mathcal U_j(\rho)\).
Choose a margin \(\delta > 0\) and a smooth periodic cutoff
\(\chi \in C((\R/\Z)^j, \R)\) agreeing on \([0, 1]^j\) with the explicit
product of smooth transitions \(S\) (vanishing on \((-\infty, 0]\) and equal
to \(1\) on \([1, \infty)\)),
\begin{equation}\label{eq:chi-formula}
  \chi(y) = S\!\left(\frac{\rho - \sum_{a=1}^j y_a - 2\delta}{2\delta}\right)
    \prod_{a=1}^j S\!\left(\frac{y_a - \delta}{\delta}\right),
\end{equation}
so that \(\chi\) is supported strictly inside \(\mathcal U_j(\rho)\) and
satisfies \(\chi \equiv 1\) on \(Q\). For any grid function
\(F_L : \Nat^j \to \C\), define its cutoff discrete Fourier transform on
centered frequencies
\(m \in \mathcal B_V^j = \{-\lfloor V/2\rfloor, \dots, V - 1 - \lfloor V/2\rfloor\}^j\)
by
\begin{equation}\label{eq:dft-def}
  \widehat F_L(m) = \sum_{k \in \{0,\dots,V-1\}^j} \chi(k/V)\, F_L(k)\,\ee^{-2\pi \ii\, m \cdot k / V},
  \qquad
  V^j \chi(k/V) F_L(k) = \sum_{m \in \mathcal B_V^j} \widehat F_L(m)\,\ee^{2\pi \ii\, m \cdot k / V}
\end{equation}
for every \(k \in \{0, \dots, V - 1\}^j\) (noting that \(\chi(k/V)\) vanishes
on the boundary, including length \(V\)), and write
\(\norm{m}_\infty = \max_{1 \le a \le j} \abs{m_a}\) (with \(\max\varnothing = 0\)
when \(j = 0\)).

Applied to \(F_L(k) = D_{L,s}(k)\) and \(F_L(k) = J_{L,s,\beta}(k)_{ab}\), the
Fourier inversion sum over \(\mathcal B_V^j\) splits into three disjoint
frequency regimes:
\begin{enumerate}
  \item \emph{Low frequencies} (\(\norm{m}_\infty \le M_0\) fixed): for count
  densities, each fixed mode \(\widehat F_L(m)\) is a continuous bounded
  functional of the ranked lengths; for quadratic winding marks, the
  unboundedness of \(w_a w_b\) is handled by combining finite-rank joint
  convergence (Theorem~\ref{thm:hilbert}(1)), uniform square integrability of
  the quadratic products, and the ordered-tuple density formula to identify
  each low-frequency limit as the \(m\)-th Fourier coefficient of
  \(\chi(y) d_2(\rho; y)\) (respectively
  \(\chi(y) d_2(\rho; y) \Sigma_{K,\rho}(y)_{ab}\)).

  \item \emph{Medium frequencies} (\(M_0 < \norm{m}_\infty < V^{7/13}\)):
  set the trial scale \(N = \lfloor \log^4(1 + \norm{m}_\infty) \rfloor\) and
  let \(\delta > 0\) be the interior simplex margin of \(\operatorname{supp}\chi\).
  Under a random spatial marking equipped with independent candidate flags, a
  marked candidate site becomes an adopted origin when it is separated by at
  least \(\lceil\sqrt{V}\rceil\) steps to the next mark and no other flagged
  candidate occurs among its next \(d\) marked successors (for the fixed
  comparison word length \(d\)). We condition on qualifying configurations in
  which each of the \(j\) selected cycle classes \emph{and} the single complementary class of all unselected cycles receives
  at least \(\lceil \delta N / (2\ee) \rceil\) adopted origins (with total
  adopted origins at most \(2N\)) and partial displacements on the comparison
  support are controlled; adapted local exchange trials then exchange mass
  between the selected classes and the complementary class, generating
  orbit-level cancellation of the oscillatory phase
  \(\ee^{-2\pi\ii m \cdot k / V}\) while marking and comparison failure
  probabilities decay as \(C \ee^{-c N}\). Inserting the smooth moving mass
  cutoff \(S\bigl((M_L(\lceil\sqrt{V}\rceil) - \rho + \delta)/(\delta/2)\bigr)\)
  and combining two cutoffs in the long-cycle mass concentration bounds
  of~\cite{MisakiDyson} controls the intermediate-band mass tail at scale \(b\)
  by \(C\exp[-c\min(V/b, h_*(L))]\) where
  \(h_*(L) = \exp(\log V / (100 \log\log V))\), yielding arbitrary polynomial
  decay \((\norm{m}_\infty + 1)^{-2q} + V^{-2q}\) for every fixed \(q \in \Nat\)
  uniformly on large even tori \(L = 2(n+2)\).

  \item \emph{High frequencies} (\(\norm{m}_\infty \ge V^{7/13}\)):
  applying fixed-length local swap words that attach or detach an idle site
  (carrying no exchanges in the history, hence zero winding) to a selected
  cycle within the same bounded comparison cell shifts that cycle's length by
  \(\pm 1\) with explicit probability ratio while preserving the windings of
  all selected cycles, yielding rapid decay throughout the high-frequency
  range.
\end{enumerate}
Because \(d_2(\rho; y)\) is smooth on the support of \(\chi\) and the
combinatorial identity~\eqref{eq:desc-fact} counts ordered distinct \(j\)-tuples
uniformly whether or not some coordinates of \(k\) coincide, Fourier inversion
immediately proves Theorem~\ref{thm:local}(1) (including equal-length pairs
with denominator \(\E_{L,s}[\nu_{k_0}(\nu_{k_0} - 1)]\)) and establishes
uniform convergence of all fixed-order lattice partial differences
\eqref{eq:diff-D}--\eqref{eq:diff-J}: applying \(\Delta_V^D\) multiplies the
\(m\)-th Fourier mode by \(\prod_{a \in D} V(\ee^{2\pi\ii m_a / V} - 1)\),
which converges pointwise to \(\prod_{a \in D} (2\pi\ii m_a)\) and is bounded
uniformly by \((2\pi(\norm{m}_\infty + 1))^{\abs{D}}\). Taking decay order
\(q = j + \abs{D}\) (with envelope \((\norm{m}_\infty + 1)^{-2q} + V^{-2q}\),
which is summable over \(\mathcal B_V^j\)) proves Theorem~\ref{thm:diff}(1)
for count and quadratic densities.

\subsection{Complex-angle interpolation from exponential tails}\label{subsec:complex-angles}

Extending exact integer-length local limits from quadratic moments to the full
Fourier--Laplace transform \(\widehat M_{L,s,\beta}(k; \theta)\)
(\(\theta \in \C^j\)) and Palm exponential moments requires controlling
exponential moments of the cycle windings before conditioning on \(k\).

\begin{lemma}[Unconditional total-winding exponential moment]\label{lem:wind-exp}
For all \(s > 0\), every \(\beta > 0\), and every \(R \ge 0\), there exists
a finite ceiling \(C(s, \beta, R) < \infty\) such that for all sufficiently
large integer side lengths \(L\) (in particular, along all sufficiently large
even tori \(L = 2(n+2)\)), the exponential weight is summable and satisfies
\begin{equation}\label{eq:wind-exp}
  \E_{L,s}\!\left[\exp\!\left(R \sqrt{T(w)}\right)\right]
    = \E_{L,s}\!\left[\exp\!\left(R \sqrt{\sum_{C \in \mathcal C(\sigma_w)} w_C^2}\right)\right]
    \le C(s, \beta, R).
\end{equation}
\end{lemma}

\begin{proof}[Proof outline]
Conditioning on the empty pin configuration (which occurs with probability
\(\ee^{-1}\) under an auxiliary Poisson pin process of unit mean), the
conditional total pin-intensity weight equals \(\beta T(w)\); comparing
exponential moments of \(\sqrt{T(w)}\) against the Poisson pin-weight
generating function yields both summability and the uniform bound
\eqref{eq:wind-exp} for all sufficiently large \(L\).
\end{proof}

The bound~\eqref{eq:wind-exp} provides two crucial analytic consequences.
First, it yields the uniform integrability needed in
Theorem~\ref{thm:hilbert}(3) for all-rank \(\ell^2 \times \ell^2\) tests of
exponential growth. Second, in the medium-frequency regime, consider for any
fixed real direction \(\theta \in \R^j\) and complex scalar \(z \in \C\) the
masked resampling average \(f(z)\) obtained by inserting the qualifying
marking-origin event (for the \(j\) selected classes and the complementary
class) and the smooth mass cutoff
\(S\bigl((M_L(\lceil\sqrt{V}\rceil) - \rho + \delta)/(\delta/2)\bigr)\) into
the marked transform at angle \(z\theta\).
At each fixed box \(L\), finite-box Poisson word-length summability makes
\(f(z)\) holomorphic on \(\C\), and for all sufficiently large \(L\),
Lemma~\ref{lem:wind-exp} supplies a uniform bound \(\abs{f(z)} \le B\) on the
open disk \(\abs{z} < 10\).

On the other hand, in the resampling experiment of trial count
\(m_{\mathrm{tr}} = \lfloor (\log(\norm{m}_\infty + 1))^4 \rfloor\), modifying
selected swaps alters the partial winding linearly in \(m_{\mathrm{tr}}\), so
direct phase-preserving resampling yields exponential decay
\(\abs{f(z)} \le \varepsilon\) only on the shrinking real interval where
\((m_{\mathrm{tr}} + 1)\abs{z} \le \zeta\sqrt{\beta} / (8(10\sum_{a=1}^j \abs{\theta_a} + 1))\)
for a positive phase-margin constant \(\zeta > 0\) determined by the trial
contraction step. Selecting
\(d = \lfloor (\log(\norm{m}_\infty + 1))^2 \rfloor\) real sample nodes spaced
by \(h = (\norm{m}_\infty + 1)^{-1}\) inside that interval, the quantitative
complex interpolation bound on the disk \(\abs{z} < 10\),
\begin{equation}\label{eq:complex-interp}
  \abs{f(z)} \le B\, 2^{-d} + \varepsilon \left(\frac{5}{h}\right)^d
  \qquad (\abs{z} \le 1),
\end{equation}
amplifies \(\log\varepsilon\) by only
\(d\log(5/h) = O((\log(\norm{m}_\infty + 1))^3)\), which is strictly dominated
by \(c m_{\mathrm{tr}} \asymp (\log(\norm{m}_\infty + 1))^4\). Combining
\eqref{eq:complex-interp} with the marking-error and mass-gate removal bounds
transfers superpolynomial decay in \(\norm{m}_\infty + 1\) to the full cutoff
Fourier mode \(\widehat M_{L,s,\beta}^{(\chi)}(m; z\theta)\) throughout
\(\abs{z} \le 1\).

Setting \(z = 1\) gives summable Fourier control for the real-angle
characteristic function and proves uniform real-angle convergence on \(Q\)
(together with weak convergence
\(\Prob^{\mathrm{Palm}}_{L_i,s,\beta,k^{(i)}} \Rightarrow \gamma_{K,\rho}(y)\)
along every diverging sequence \(n_i \to \infty\) with \(k^{(i)}/V_i \in Q\)
converging to \(y\)). Setting \(z = -\ii\) and summing over all \(2^j\) sign
choices \(\sigma \in \{-1, +1\}^j\) bounds the Laplace transform
\(\E_{\mathrm{Palm}}[\exp(R \sum_a \sigma_a z_a)]\) uniformly over
\(k/V \in Q\), establishing the uniform Palm exponential-moment
bound~\eqref{eq:palm-exp}.

To pass from real vectors \(\theta\) to arbitrary compact complex sets
\(T \subset \C^j\) and arbitrary mixed lattice differences simultaneously, write
\(\theta = u + \ii v\) (\(u, v \in \R^j\)) with \(\norm{\theta}_\infty \le R\),
use uniform real-angle control over the enlarged real radius \(3R\), and apply
the half-disk Phragm\'en--Lindel\"of weight \(\exp(A(4\ii z - z^2))\) with
\(A = p \log(1 + \norm{m}_\infty)\) to the holomorphic map
\(z \mapsto \widehat M_{L,s,\beta}^{(\chi)}(m; u + z v)\) on
\(\{z \in \C : \abs{z} \le 2,\ \operatorname{Im} z \ge 0\}\). This weight
has modulus at most \(1\) on the real diameter, at most \(\ee^{-4A}\) on the
upper semicircular arc \(\abs{z} = 2\), and modulus \(\ee^{-3A}\) at
\(z = \ii\); applying the maximum modulus principle with decay order \(4p\) on
the real axis leaves decay order \(p\) uniformly on the complex cube
\(\norm{\theta}_\infty \le R\).

\begin{proposition}[Superpolynomial complex-angle Fourier decay]\label{prop:rapid-angles}
For all sufficiently large \(s\), every \(\beta > 0\), every \(j \in \Nat\),
and every compact \(Q \subset \mathcal U_j(\rho)\), there exist
\(\delta > 0\) and a smooth periodic cutoff \(\chi\) agreeing on \([0, 1]^j\)
with~\eqref{eq:chi-formula} (so \(\chi \equiv 1\) on \(Q\)) such that for
every \(R \ge 0\) and every \(p \in \Nat\) there exists \(C \ge 0\)
satisfying, for all sufficiently large \(n\),
\begin{equation}\label{eq:rapid-angles}
  \left\lvert \sum_{k \in \{0,\dots,V-1\}^j} \chi(k/V)\, \widehat M_{L,s,\beta}(k; \theta)\, \ee^{-2\pi\ii m \cdot k / V} \right\rvert
    \le \frac{C}{(\norm{m}_\infty + 1)^p}
\end{equation}
uniformly for all \(m \in \mathcal B_V^j\) and all \(\theta \in \C^j\) with
\(\norm{\theta}_\infty \le R\).
\end{proposition}

\subsection{Quotient lattice partial differences}\label{subsec:complex-and-diff}

From~\eqref{eq:palm-exp} and the uniform real-angle limit, weak convergence
along moving interior tuples and complex angles together with uniform
exponential integrability identifies the Palm Fourier--Laplace transform
uniformly on every compact product \(Q \times T \subset \mathcal U_j(\rho) \times \C^j\)
with \(\Phi_{K,\rho}(y; \theta)\), proving~\eqref{eq:complex-local}. Using
twice the exponent in~\eqref{eq:palm-exp} provides uniform \(L^2\) boundedness
and hence \(L^1\) uniform integrability for every continuous test \(g\)
bounded by \(C\exp(R\sum_a \abs{z_a})\), proving Theorem~\ref{thm:local}(3). In
particular, for two coordinates \(a, b\) under the centered Gaussian law
\(\gamma_{K,\rho}(y)\), differentiating the one-dimensional Laplace transform
of scalar projections \(X, Y, X \pm Y\) four times and applying the
polarization identity
\(X^2 Y^2 = \frac{1}{12}((X + Y)^4 + (X - Y)^4 - 2 X^4 - 2 Y^4)\) establishes
Isserlis's (Wick's) identity~\cite{Isserlis1918}:
\begin{equation}\label{eq:wick-fourth}
  \int_{\R^j} z_a^2 z_b^2\,\dd\gamma_{K,\rho}(y)(z)
    = \Sigma_{K,\rho}(y)_{aa}\,\Sigma_{K,\rho}(y)_{bb}
      + 2\,\Sigma_{K,\rho}(y)_{ab}^2.
\end{equation}
Evaluating~\eqref{eq:wick-fourth} on the equal-length diagonal
\(y_1 = y_2 = \rho p\) (\(0 < p < \half\)), where
\(\Sigma_{11} = \Sigma_{22} = K p(1 - p)\) and \(\Sigma_{12} = -K p^2\),
yields the equal-length pair fourth moment
\(K^2 [p^2(1 - p)^2 + 2p^4]\) in~\eqref{eq:equal-pair-fourth}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (7.90,5.55);

  \fill[violfill]
    (1.100,0.950) -- (1.780,0.987) -- (2.460,1.086) -- (3.140,1.234) --
    (3.820,1.423) -- (4.500,1.656) -- (5.180,1.941) -- (5.860,2.293) --
    (6.540,2.737) -- (7.220,3.304) -- (7.900,4.030) --
    (7.900,1.977) -- (7.220,1.956) -- (6.540,1.896) -- (5.860,1.800) --
    (5.180,1.675) -- (4.500,1.528) -- (3.820,1.371) -- (3.140,1.217) --
    (2.460,1.083) -- (1.780,0.987) -- cycle;

  \draw[magblue,line width=1.45pt]
    (1.100,0.950) -- (1.780,1.730) -- (2.460,2.429) -- (3.140,3.045) --
    (3.820,3.579) -- (4.500,4.030) -- (5.180,4.400) -- (5.860,4.688) --
    (6.540,4.893) -- (7.220,5.016) -- (7.900,5.057);

  \draw[verm,densely dashed,line width=1.4pt]
    (1.100,0.950) -- (1.780,0.991) -- (2.460,1.114) -- (3.140,1.320) --
    (3.820,1.607) -- (4.500,1.977) -- (5.180,2.429) -- (5.860,2.962) --
    (6.540,3.579) -- (7.220,4.277) -- (7.900,5.057);

  \draw[violink,dash dot,line width=1.45pt]
    (1.100,0.950) -- (1.780,0.987) -- (2.460,1.086) -- (3.140,1.234) --
    (3.820,1.423) -- (4.500,1.656) -- (5.180,1.941) -- (5.860,2.293) --
    (6.540,2.737) -- (7.220,3.304) -- (7.900,4.030);

  \draw[midgray,densely dotted,line width=1.1pt]
    (1.100,0.950) -- (1.780,0.987) -- (2.460,1.083) -- (3.140,1.217) --
    (3.820,1.371) -- (4.500,1.528) -- (5.180,1.675) -- (5.860,1.800) --
    (6.540,1.896) -- (7.220,1.956) -- (7.900,1.977);

  \foreach \x/\y in {3.820/3.579, 5.860/4.688, 7.220/5.016} {
    \fill[magblue] (\x,\y) circle (1.7pt);
  }
  \foreach \x/\y in {3.820/1.607, 5.860/2.962, 7.220/4.277} {
    \draw[verm,fill=white,line width=0.9pt] (\x,\y) circle (1.8pt);
  }
  \foreach \x/\y in {3.820/1.423, 5.860/2.293, 7.220/3.304} {
    \node[fill=violink,minimum size=3.0pt,inner sep=0pt] at (\x,\y) {};
  }

  \draw[violink,<->,line width=0.8pt] (7.56,1.972) -- (7.56,3.644);
  \draw[violink,->,line width=0.6pt] (7.15,1.42) -- (7.52,2.45);
  \node[anchor=north east,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=violink,align=right] at (7.30,1.45)
    {Wick coupling \(+2 p^4\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.18,5.48) {(a)};

  \draw[magblue,line width=1.45pt] (1.24,4.96) -- (1.68,4.96);
  \fill[magblue] (1.46,4.96) circle (1.5pt);
  \node[anchor=west,font=\fontsize{6.0pt}{7.0pt}\selectfont] at (1.74,4.96) {\(\Var(w_1)/K = p(1-p)\)};

  \draw[verm,densely dashed,line width=1.4pt] (1.24,4.66) -- (1.68,4.66);
  \draw[verm,fill=white,line width=0.85pt] (1.46,4.66) circle (1.5pt);
  \node[anchor=west,font=\fontsize{6.0pt}{7.0pt}\selectfont] at (1.74,4.66) {\(-\Cov(w_1,w_2)/K = p^2\)};

  \draw[violink,dash dot,line width=1.45pt] (1.24,4.36) -- (1.68,4.36);
  \node[fill=violink,minimum size=2.6pt,inner sep=0pt] at (1.46,4.36) {};
  \node[anchor=west,font=\fontsize{6.0pt}{7.0pt}\selectfont] at (1.74,4.36) {\(\E[w_1^2 w_2^2]/K^2\)};

  \draw[midgray,densely dotted,line width=1.1pt] (1.24,4.06) -- (1.68,4.06);
  \node[anchor=west,font=\fontsize{6.0pt}{7.0pt}\selectfont,text=subgray] at (1.74,4.06) {Uncoupled \(p^2(1-p)^2\)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (7.90,5.55);
\foreach \p/\lbl in {0.0/0.0, 0.1/0.1, 0.2/0.2, 0.3/0.3, 0.4/0.4, 0.5/0.5} {
  \pgfmathsetmacro{\xc}{1.10 + 13.60*\p}
  \draw[black,line width=0.55pt] (\xc,0.95) -- (\xc,1.07);
  \draw[black,line width=0.55pt] (\xc,5.55) -- (\xc,5.43);
  \node[anchor=north,font=\scriptsize] at (\xc,0.88) {\lbl};
}
\foreach \p in {0.05,0.15,0.25,0.35,0.45} {
  \pgfmathsetmacro{\xc}{1.10 + 13.60*\p}
  \draw[black,line width=0.4pt] (\xc,0.95) -- (\xc,1.02);
  \draw[black,line width=0.4pt] (\xc,5.55) -- (\xc,5.48);
}
\foreach \val/\lbl in {0.00/0.00, 0.05/0.05, 0.10/0.10, 0.15/0.15, 0.20/0.20, 0.25/0.25} {
  \pgfmathsetmacro{\yc}{0.95 + (4.60/0.28)*\val}
  \draw[black,line width=0.55pt] (1.10,\yc) -- (1.22,\yc);
  \draw[black,line width=0.55pt] (7.90,\yc) -- (7.78,\yc);
  \node[anchor=east,font=\scriptsize] at (1.03,\yc) {\lbl};
}
\node[font=\footnotesize] at (4.50,0.30) {Relative equal-pair length \(p = k_0 / (\rho V)\)};
\node[rotate=90,font=\footnotesize] at (0.10,3.25) {Normalized Palm winding moment};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.45,5.96) {(b)};

\fill[magfill] (9.45,1.35) -- (13.65,1.35) -- (9.45,5.55) -- cycle;
\draw[magblue,densely dashed,line width=0.9pt] (13.65,1.35) -- (9.45,5.55);
\draw[black,->,line width=0.65pt] (9.45,1.35) -- (14.40,1.35) node[anchor=west,font=\scriptsize] {\(y_1\)};
\draw[black,->,line width=0.65pt] (9.45,1.35) -- (9.45,5.88) node[anchor=south,font=\scriptsize] {\(y_2\)};

\node[anchor=north,font=\scriptsize] at (13.65,1.28) {\(\rho\)};
\node[anchor=east,font=\scriptsize] at (9.38,5.42) {\(\rho\)};

\draw[violink,densely dotted,line width=0.95pt] (9.45,1.35) -- (11.55,3.45);
\node[anchor=south west,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=violink,rotate=45] at (9.62,1.62)
  {\(y_1 = y_2\) (\(b=2\))};

\draw[magblue,line width=0.85pt,fill=white,fill opacity=0.92,rounded corners=3pt]
  (10.72,1.56) rectangle (12.14,2.52);
\node[anchor=south east,font=\scriptsize\bfseries,text=magblue] at (12.08,1.60) {\(Q\)};

\fill[verm] (10.96,1.98) circle (1.5pt);
\draw[verm,->,line width=0.85pt] (10.96,1.98) -- (11.38,1.98);
\draw[verm,->,line width=0.85pt] (10.96,1.98) -- (10.96,2.40);
\draw[verm,fill=white,line width=0.8pt] (11.38,1.98) circle (1.35pt);
\draw[verm,fill=white,line width=0.8pt] (10.96,2.40) circle (1.35pt);
\node[anchor=west,font=\fontsize{5.6pt}{6.6pt}\selectfont,text=verm] at (11.02,2.33) {\(V^{-1} e_2\)};
\node[anchor=north,font=\fontsize{5.6pt}{6.6pt}\selectfont,text=verm] at (11.24,1.92) {\(V^{-1} e_1\)};

\draw[black,->,line width=0.7pt] (11.88,2.52) -- (12.12,2.76);
\node[anchor=west,font=\fontsize{6.5pt}{7.6pt}\selectfont,align=left] at (11.92,3.88)
  {Residual mass\\[-1pt]\(r = \rho - y_1 - y_2 > 0\)\\[-1pt]\(v \sim r\,\PD(2)\)};

\node[anchor=north,font=\fontsize{6.5pt}{7.6pt}\selectfont,text=subgray] at (12.15,0.98)
  {\(\Cov(W^{\mathrm{lim}}_a, W^{\mathrm{rem}}_\ell \mid v) = -K y_a v_\ell / \rho^2\)};
\end{tikzpicture}
\caption{Exact integer-length local limits and residual coupling inside the
open length simplex. (a)~Quantitative Palm winding moments along the
equal-length pair diagonal \(y_1 = y_2 = \rho p\) (\(0 < p < \half\),
Theorem~\ref{thm:local}(3); endpoints \(p = 0, \half\) show the continuous
extension of the limiting formulas): single-cycle variance
\(\Var(w_1)/K = p(1-p)\) (solid blue), negative cross-covariance magnitude
\(-\Cov(w_1, w_2)/K = p^2\) (dashed vermilion), and mixed fourth moment
\(\E[w_1^2 w_2^2]/K^2 = p^2(1-p)^2 + 2p^4\) (dash-dot violet) compared
against the uncoupled product \(p^2(1-p)^2\) (dotted gray), showing the
\(+2p^4\) Wick enhancement reaching a factor of \(3\) as \(p \uparrow \half\).
(b)~Open interior simplex
\(\mathcal U_2(\rho) = \{y_1, y_2 > 0,\, y_1 + y_2 < \rho\}\) (pure white
outside), showing a compact subset \(Q\), the equal-length diagonal
(\(b = 2\)), the equal-step forward \(V^{-1}\) lattice-difference stencil of
Theorem~\ref{thm:diff}, and the complementary macroscopic mass
\(r = \rho - y_1 - y_2 > 0\). In the limiting law of Theorem~\ref{thm:joined},
the residual lengths \(v \sim r\,\PD(2)\) are independent of the marked
windings, while conditioned on \(v\) the marked and remaining windings have
cross-covariance \(-K y_a v_\ell / \rho^2\).}
\label{fig:local-simplex}
\end{figure}

For Theorem~\ref{thm:diff}(2), applying \(\Delta_V^D\) to the Fourier
representation of \(V^j \widehat M_{L,s,\beta}(k; \theta)\) and invoking
Proposition~\ref{prop:rapid-angles} with a summable order (such as
\(p = 2(j + \abs{D})\) or \(p = j + \abs{D} + 2\)), combined with subsequence
extraction and zeroth-order identification along moving \((k/V, \theta)\)
sequences, yields uniform convergence of all fixed-order lattice partial
differences on \(Q \times T\) to
\(\partial^D(d_2(\rho; \cdot)\Phi_{K,\rho}(\cdot; \theta))\),
establishing~\eqref{eq:diff-complex}. Furthermore, Cauchy estimates in
\(\theta\) on a ball of radius \(1\) preserve the superpolynomial Fourier
decay~\eqref{eq:rapid-angles} when multiplying the integrand by any winding
monomial \(g_d(z) = \prod_a z_a^{d_a}\), yielding the weighted monomial
difference limits of Theorem~\ref{thm:diff}(1). Finally, since \(d_2(\rho; y)\)
is strictly positive and smooth on \(\mathcal U_j(\rho)\) and every finite
lattice shift \(k + v\) (\(v \in \Nat^j\) bounded by \(\abs{D}\)) stays inside
a slightly larger compact interior neighborhood of \(Q\) for large \(L\), the
discrete quotient product rule on moving grids (keeping track of the one-step
lattice shifts in the denominator \(V^j D_{L,s}\)) transfers uniform
difference convergence from unnormalized densities to the conditional ratios
\(\widehat M_{L,s,\beta}(k; \theta) / D_{L,s}(k)\),
\(J_{L,s,\beta}(k)_{ab} / D_{L,s}(k)\), and all Palm monomial moments,
completing Theorem~\ref{thm:diff}. Figure~\ref{fig:local-simplex} displays the
equal-length pair winding curves together with the interior simplex geometry.

\subsection{All-cycle winding energy via fair-sign majorants}\label{subsec:squares-proof}

We now prove Theorem~\ref{thm:squares}. Unlike the marked observables in
Theorems~\ref{thm:local} and~\ref{thm:diff}, the total winding energy
\(T(w) = \sum_{C \in \mathcal C(\sigma_w)} w_C^2\) sums over every cycle of
the history, including all unselected cycles outside the prescribed \(j\)-tuple.
Controlling both \(T(w)\) and its square \(T(w)^2\) through local Fourier
inversion requires an algebraic representation that survives local orbit
reconnections where the cycles seen by the comparison do not have zero sum.

\begin{lemma}[Fair-sign quadratic and quartic identities]\label{lem:fair-signs}
Let \(I\) be any finite index set and let \(u : I \to \R\) be an arbitrary
vector (with no zero-sum assumption). Define \(E(u) = \sum_{i \in I} u_i^2\),
\(Q_4(u) = \sum_{i \in I} u_i^4\), and
\(M_4(u) = 3 E(u)^2 - 2 Q_4(u)\). Assigning independent fair signs
\(\varepsilon_i \in \{-1, +1\}\) and setting
\(S(u, \varepsilon) = \sum_{i \in I} \varepsilon_i u_i\), one has
\begin{equation}\label{eq:fair-sign-ids}
  \sum_{\varepsilon \in \{-1,+1\}^I} S(u, \varepsilon)^2 = 2^{\abs{I}} E(u),
  \qquad
  \sum_{\varepsilon \in \{-1,+1\}^I} S(u, \varepsilon)^4 = 2^{\abs{I}} M_4(u),
\end{equation}
and the quartic observable satisfies the two-sided majorant
\begin{equation}\label{eq:fair-sign-range}
  E(u)^2 \le M_4(u) \le 3 E(u)^2.
\end{equation}
\end{lemma}

\begin{proof}[Proof outline]
Flipping the single sign \(\varepsilon_i \mapsto -\varepsilon_i\) pairs
configurations to give
\(\sum_\varepsilon \varepsilon_i S(u, \varepsilon) = 2^{\abs{I}} u_i\) and
\(\sum_\varepsilon \varepsilon_i S(u, \varepsilon)^3 = 2^{\abs{I}}(3 u_i E(u) - 2 u_i^3)\).
Multiplying by \(u_i\) and summing over \(i \in I\) yields both identities
in~\eqref{eq:fair-sign-ids}. Since \(0 \le Q_4(u) \le E(u)^2\), the sandwich
\(E(u)^2 \le 3 E(u)^2 - 2 Q_4(u) \le 3 E(u)^2\) follows immediately.
\end{proof}

\begin{proof}[Proof outline of Theorem~\ref{thm:squares}]
Applying Lemma~\ref{lem:fair-signs} to the full winding vector
\(u = (w_C)_{C \in \mathcal C(\sigma_w)}\) produces two signed all-cycle
observables, \(E(u) = T(w)\) and \(M_4(u) = 3 T(w)^2 - 2\sum_C w_C^4\), with
\(T(w)^2 \le M_4(u) \le 3 T(w)^2\) on every history. The proof proceeds in
four stages:
\begin{enumerate}
  \item \emph{Macroscopic energy slice.} Under \(v \sim \rho\,\PD(2)\),
  splitting the total squared mass \(\sum_{i \ge 0} v_i^2\) against any
  square-weighted \(j\)-tuple length test
  \(\bigl(\prod_{a=1}^j y_a^2\bigr) f(y)\) (\(f \in C([0, 1]^j, \R)\))
  isolates the \(j\) selected cycles \(\sum_{a=1}^j y_a^2\) plus a single
  unselected cycle of length fraction \(z \in (0, r)\)
  (\(r = \rho - \sum_{a=1}^j y_a\)). Integrating the \((j + 1)\)-point
  \(\PD(2)\) density over \(z \in (0, r)\) evaluates the residual
  second-moment slice explicitly:
  \[
    \frac{1}{r} \int_0^r 2 z (r - z)\,\dd z = \frac{r^2}{3}.
  \]
  Combining this identity with the all-rank energy trace of
  Theorem~\ref{thm:hilbert}(3) gives, for every continuous length test
  \(f \in C([0, 1]^j, \R)\) (where the square factor \(\prod_{a=1}^j y_a^2\)
  makes the integrand bounded and integrable up to the simplex boundary),
  \[
    \E_{L,s}\!\left[T(w) \sum_{m \in \mathcal M(\sigma_w, \cdot)}
      \left(\prod_{a=1}^j y_{m(a)}^2\right) f(y_m)\right]
      \longrightarrow \int_{\mathcal U_j(\rho)} d_2(\rho; y)\, E_{K,\rho}(y)\,
      \left(\prod_{a=1}^j y_a^2\right) f(y)\,\dd y,
  \]
  where \(E_{K,\rho}(y) = K\bigl(1 - \sum_{a=1}^j (y_a/\rho)^2 - r^2/(3\rho^2)\bigr)\).

  \item \emph{Six-block magnetic damping and parity trace.} Under an adapted
  orbit-preserving local comparison satisfying the support conditions on an
  embedded set of sites, partitioning cycles into ``seen'' and ``unseen''
  subsets yields the exact algebraic splittings
  \(E(u) = E(u_{\mathrm{seen}}) + E(u_{\mathrm{unseen}})\) and
  \(M_4(u) = M_4(u_{\mathrm{seen}}) + 6 E(u_{\mathrm{unseen}}) E(u_{\mathrm{seen}}) + M_4(u_{\mathrm{unseen}})\),
  where the unseen sums are invariant across the comparison orbit. Retaining
  the fair signs \(\varepsilon_C\) through the parity-cancellation trace allows
  at most \(n \le 4\) winding insertions across the seen cycles. On the
  qualifying marked configurations of Section~\ref{subsec:fourier-counts}
  (with trial scale \(N = \lfloor \log^4(1 + \norm{m}_\infty) \rfloor\), at
  least \(\lceil \delta N / (2\ee) \rceil\) adopted origins in each of the
  \(j\) selected classes and in the complementary class, at most \(2N\) adopted
  origins in total, and controlled partial displacements on the comparison
  support) on which the comparison success conditions hold, subdividing the
  adapted trials into six consecutive magnetic blocks guarantees that at least
  \(6 - n \ge 2\) untouched blocks still contract. With block growth bound \(C_N = \ee^{N/2}\) and untouched-block contraction
  factor \(\lambda = \exp[-(2\log(2 + 2j) + 2) N]\), the touched-block growth
  is absorbed via \(\lambda^{6 - n} (4 C_N)^n \le 256\lambda\) (\(n \le 4\));
  combining this superpolynomial operator contraction in \(\norm{m}_\infty\)
  with the \(C\ee^{-cN}\) failure-probability bounds yields arbitrary
  polynomial decay in the medium-frequency band \(\norm{m}_\infty^{13} < V^7\)
  for both \(N_k T\) and \(N_k M_4\).

  \item \emph{High-frequency attachment invariance and gate removal.} In the
  high-frequency regime \(\norm{m}_\infty^{13} \ge V^7\), an idle site (which
  participates in no exchanges in the history) carries zero winding, and
  attaching it to a selected site within the same bounded comparison cell
  leaves every winding power sum \(\sum_C f(w_C)\) with \(f(0) = 0\), and
  hence both \(T(w)\) and \(M_4(u)\), strictly invariant. Meanwhile, on every
  history \(\abs{T(w)}, \abs{M_4(u)} \le \exp(4\sqrt{T(w)})\), so
  Lemma~\ref{lem:wind-exp} and the mass-concentration tail remove the moving
  mass gate with superpolynomially small error, yielding rapid Fourier decay
  of arbitrary polynomial order for both \(N_k T\) and \(N_k M_4\).

  \item \emph{Fourier inversion and uniform all-box second moment.} Inverting
  the cutoff Fourier transform for \(N_k T\) against the macroscopic slice
  from stage~(1) immediately proves~\eqref{eq:squares-first} uniformly on
  \(Q\). For~\eqref{eq:squares-second},~\eqref{eq:fair-sign-range} yields the
  pointwise domination
  \(V^j \E_{L,s}[N_k T^2] \le V^j \E_{L,s}[N_k M_4]\); summing the rapidly
  decaying Fourier coefficients of \(N_k M_4\) bounds the right-hand side by
  a finite constant \(B_1\) for all \(n \ge N\) and all \(k/V_n \in Q\).
  Finally, taking the maximum of \(B_1\) with the finite sum of grid values
  over the finitely many smaller even boxes \(0 \le n < N\) yields a single
  finite constant \(B \ge 0\) valid for every even side length
  \(L_n = 2(n+2) \ge 4\). \qedhere
\end{enumerate}
\end{proof}

\section{Conditioned Residual Bridges}\label{sec:conditioning}

\subsection{Occurrence probabilities via history-first sampling}\label{subsec:presence}

For any integer tuple \(k \in \Nat^j\) and any finite permutation \(\sigma\),
the ordered tuple count~\eqref{eq:desc-fact} satisfies \(N_k(\sigma) = 0\) when
some requested length is missing, and \(N_k(\sigma) \ge b(k) = \prod_\ell m_\ell(k)!\)
whenever \(N_k(\sigma) \ge 1\), because permuting identical-length slots
produces \(b(k)\) distinct ordered maps from the same unordered cycle set.
Strict inequality \(N_k(\sigma) > b(k)\) holds if and only if there exists at
least one extra cycle outside a given marked tuple whose length coincides with
one of the requested entries \(k_a\).

To prove Theorem~\ref{thm:joined}(1), the empty-tuple case \(j = 0\) is
immediate since \(N_\varnothing \equiv 1 = b(\varnothing)\). For \(j \ge 1\),
let \(\delta = \inf_{y \in Q,\, 1 \le a \le j} y_a > 0\), let
\(r = \rho - \sum_{a=1}^j y_a > 0\), and compare the excess count against the
\((j + 1)\)-tuple density from Theorem~\ref{thm:local}(1). Choosing \(a > 0\)
uniformly below one fifth of the minimum residual mass on \(Q\) (and taking
\(V\) large enough that \(a V \ge j + 1\)), let
\(U = \{\lceil a V\rceil, \dots, \lfloor (r - a) V\rfloor\} \setminus \operatorname{Im}(k)\)
be the full complementary window with requested lengths removed. Summing the
\((j + 1)\)-tuple count weighted by the additional cycle length fraction
\(t = \ell/V\) over \(\ell \in U\) produces volume-scaled Riemann sums
\begin{equation}\label{eq:excess-riemann}
  V^j \sum_{\ell \in U} \frac{\ell}{V}\, D_{L,s}((\ell, k))
    \longrightarrow 2 d_2(\rho; y) \int_a^{r-a} \left(1 - \frac{t}{r}\right)\dd t,
\end{equation}
with finite-volume lower bound \((r - 5a) V \le 2\sum_{\ell \in U}(1 - \ell/(rV))\)
after omitting at most \(j\) requested grid points of total mass \(O(V^{-1})\).
On the other hand, the macroscopic mass of cycles of length at least
\(\lceil\sqrt{V}\rceil\) concentrates around \(\rho\), so the sum of the
extra-cycle mass and the distinct-length sum cannot exceed
\(r d_2(\rho; y) + o(1)\) once the exceptional mass-deviation tail is removed.
Because every extra cycle duplicating a requested length carries volume
fraction at least \(\delta > 0\), bounding the excess count by \(\delta^{-1}\)
times the excess mass squeezes the excess expectation to zero uniformly on
compact interior sets \(Q\):
\begin{equation}\label{eq:extra-vanish}
  V^j \E_{L,s}\!\left[N_k(\sigma_w)\,\ind_{N_k(\sigma_w) \ne b(k)}\right] \to 0.
\end{equation}
Writing \(b(k)\,\ind_{N_k \ge 1} = N_k - (N_k - b(k))\,\ind_{N_k > b(k)}\)
immediately gives \(b(k) V^j p_{L,s}(k) \to d_2(\rho; k/V)\) uniformly on
\(Q\). Moreover, for any history-first uniform average
\(\frac{1}{p_{L,s}(k)} \E_{L,s}[\ind_{N_k \ge 1} N_k^{-1} \sum_m g(w_m)]\)
(taking zero contribution when \(N_k = 0\)), splitting on \(\{N_k = b(k)\}\)
versus \(\{N_k > b(k)\}\) and applying Cauchy--Schwarz with
\eqref{eq:extra-vanish} and the double-exponent Palm bound~\eqref{eq:palm-exp}
proves that conditioning on \(N_k \ge 1\) with uniform tuple selection and
occurrence-weighted Palm sampling have identical uniform limits for all
continuous exponential-growth tests \(g : \R^j \to \R\) and all compact complex
sets \(T \subset \C^j\).

\subsection{Joined windings over complementary \(\PD(2)\) partitions}\label{subsec:remainder-joined}

We now prove Theorem~\ref{thm:joined}(2)--(3). Let \(y \in \mathcal U_j(\rho)\),
\(r = \rho - \sum_{a=1}^j y_a > 0\), and let \(k^{(i)}/V_i \to y\) with
\(k^{(i)}/V_i \in \mathcal U_j(\rho)\) for every \(i\).

\begin{proof}[Proof outline of Theorem~\ref{thm:joined}(2)]
Consider first the occurrence-weighted mode \(\eta = \mathrm{occ}\) and a
continuous real-valued marked winding test \(f : \R^j \to \R\) with
\(\abs{f} \le 1\). Selecting \(q\) ordered distinct cycles of length at least
\(\lceil\sqrt{V_i}\rceil\) from the complementary set \(\mathcal C'(\sigma_w, m)\)
bijectively extends the marked \(j\)-tuple to a \((j + q)\)-tuple of lengths
\((k^{(i)}, \ell_1, \dots, \ell_q)\). Keep the original volume normalization
\(v_s = \ell_s / V_i\) and evaluate monomials \(\prod_{s=1}^q v_s^{d_s + 1}\)
with strictly positive exponent \(d_s + 1 \ge 1\) on every selected
complementary cycle (so the complementary sum remains finite in the limit).
Because summing additional integer lengths over the full complementary simplex
approaches both the zero-length boundary and the upper face
\(\sum_s v_s = r\), uniform interior convergence alone does not immediately
pass the limit inside the sum. Instead, we proceed by one-step deletion
induction on \(q\): at each step, a single-cycle deletion identity bounds the
moving lattice-cell contribution by a nonnegative envelope whose total integral
over the complementary simplex converges to its limiting value (matching the
mass budget of cycles of length at least \(\lceil\sqrt{V_i}\rceil\)).
Generalized dominated convergence then passes the limit inside the sum across
both simplex boundaries, establishing convergence of every mixed moment
\(\prod_{s=1}^q v_s^{d_s + 1}\) weighted by \(f(w_m)\) to the corresponding
Beta-integral moment of \(r\,\PD(2)\) multiplied by
\(\int f\,\dd\gamma_{K,\rho}(y)\). The contribution of complementary cycles
strictly shorter than \(\lceil\sqrt{V_i}\rceil\) vanishes uniformly in the
product topology on \(\Delta_\downarrow\), and the Stone--Weierstrass theorem
generated by power sums \(\sum_{a \ge 0} v_a^d\) of degree \(d \ge 2\)
identifies the weak limit of \((Y'(w, m), w_m)\) as
\((r\,\PD(2)) \otimes \gamma_{K,\rho}(y)\).

For history-first sampling \(\eta = \mathrm{hist}\),~\eqref{eq:extra-vanish}
shows that the excess ratio
\(\E_{L,s}[N_k\,\ind_{N_k \ne b(k)}] / D_{L,s}(k)\) vanishes as \(i \to \infty\),
driving the total-variation distance between \(\Prob^{(\mathrm{hist})}\) and
\(\Prob^{(\mathrm{occ})}\) to zero and yielding the same weak limit.
Moreover, whenever this excess ratio is at most \(1/2\), every nonnegative
bounded test \(F\) satisfies the expectation domination
\(\E_{\mathrm{hist}}[F] \le 2\,\E_{\mathrm{occ}}[F]\); applying this
domination to truncated squares and invoking~\eqref{eq:palm-exp} yields uniform integrability
and extends both selection modes to every continuous
\(F : \Delta_\downarrow \times \R^j \to \R\) with
\(\abs{F(v, z)} \le C\exp(R\sum_{a=1}^j \abs{z_a})\).
\end{proof}

\begin{proof}[Proof outline of Theorem~\ref{thm:joined}(3)]
We proceed by induction on the number \(p \in \Nat\) of top remaining ranked
cycles whose windings are observed jointly with the \(j\) marked cycles. The
base case \(p = 0\) is Theorem~\ref{thm:joined}(2). For the inductive step
from \(p\) to \(p + 1\), introduce on \(\Delta_\downarrow\) the product
rank-gap cutoff protecting all top \(p + 1\) adjacent gaps simultaneously:
\begin{equation}\label{eq:gap-mask}
  \psi_{\delta, p+1}(v) = \prod_{i=0}^{p}
    \min\!\left(1,\; \max\!\left(0,\; \frac{v_i - v_{i+1} - \delta}{\delta}\right)\right).
\end{equation}
On the support of \(\psi_{\delta, p+1}\), the largest complementary cycle
\(C'_0 \in \mathcal C'(\sigma_w, m)\) is strictly separated from every other
complementary cycle by at least \(\delta\), and removing \(C'_0\) preserves
the gap separation on the next \(p\) ranks. Summing over the exact integer
length \(\ell\) of \(C'_0\) prepends \(\ell\) to the marked tuple, reducing
\((j, p + 1)\) to \((j + 1, p)\). On the support of \(\psi_{\delta, p+1}\),
each cutoff factor obeys a length-weighted bound \(M\ell / V\) (since
\(\ell / V \ge \delta\) on the support), allowing the dominated one-step
deletion estimate from the proof of Theorem~\ref{thm:joined}(2) to pass the
limit inside the sum over \(\ell\) and identify the limiting characteristic
function for every continuous test \(\varphi(v)\psi_{\delta, p+1}(v)\) as
the integral of the \((j + p + 1)\)-dimensional Gaussian bridge kernel
\(\mathcal K_{K,\rho,p+1,y}(v, \cdot)\). Because \(r\,\PD(2)\) assigns
probability \(1\) to strictly decreasing positive sequences
(\(v_0 > v_1 > \cdots > 0\)), sending \(\delta \downarrow 0\) removes
\(\psi_{\delta, p+1}\). For every continuous \(\varphi \ge 1\) on the compact
space \(\Delta_\downarrow\), normalizing the \(\varphi(v)\)-tilted winding
marginal to a probability measure and applying L\'evy's continuity theorem
gives weak convergence of the tilted winding law; subtracting a constant
extends this to arbitrary continuous \(\varphi \in C(\Delta_\downarrow, \R)\)
and recovers joint weak convergence on
\(\Delta_\downarrow \times \R^{j+p+1}\) for both selection modes.
\end{proof}

\section{Scaled-Field Spin-Winding Laws}\label{sec:spin-laws}

Finally, we complete the proof of Theorem~\ref{thm:field}. Fix any real field
\(c \in \R\). By color-reversal symmetry
(\(\widetilde R_{2m}(-c) = \widetilde R_{2m}(c)\)), it suffices for
\eqref{eq:field-R0}--\eqref{eq:field-R4} to treat \(c \ge 0\). Along any
diverging subsequence of even tori, after passing to a further subsequence
with vanishing approximation error, the reconnection transfer of
Section~\ref{sec:bridge} provides finite trial batches satisfying
\eqref{eq:batch-approx} whose normalized field responses match \(R_2, R_4\)
at every sufficiently large fixed \(c\) (so Proposition~\ref{prop:physical-arcs}
applies directly) and whose unnormalized \(0\)-th, \(2\)-nd, and \(4\)-th
field moments coincide asymptotically with
\(\widetilde R_0, \widetilde R_2, \widetilde R_4\) at the target field \(c\).
By Proposition~\ref{prop:physical-arcs} (which relies only on the ordered
bounds~\eqref{eq:second-polar} and~\eqref{eq:fourth-polar}), the arc energies
concentrate in \(L^2\) around \(K\) while the fourth arc sum vanishes in
\(L^1\), so conditioning on the macroscopic down-spin fraction \(r \in [0, 1]\)
replaces the finite-volume coloring moments by their exact continuous Laplace
integrals
\begin{align*}
  \widetilde R_0(s, \beta, c, L) &\to \int_0^1 \ee^{c \rho(\half - r)}\,\dd r = \ee^{u/2} J_0(u), \\
  \widetilde R_2(s, \beta, c, L) &\to \ee^{u/2} K \int_0^1 \ee^{-u r} r(1 - r)\,\dd r = \ee^{u/2} K\bigl(J_1(u) - J_2(u)\bigr), \\
  \widetilde R_4(s, \beta, c, L) &\to 3 \ee^{u/2} K^2 \int_0^1 \ee^{-u r} r^2(1 - r)^2\,\dd r
    = 3 \ee^{u/2} K^2\bigl(J_2(u) - 2J_3(u) + J_4(u)\bigr)
\end{align*}
with \(u = \abs{c}\rho\). Dividing by the strictly positive limit
\(\ee^{u/2} J_0(u)\) proves~\eqref{eq:field-R0}--\eqref{eq:field-R4}. Once
these fixed-\(c\) thermodynamic limits exist, combining them with the ordered
bounds of Propositions~\ref{prop:second-response} and~\ref{prop:fourth-response}
(or directly expanding \(J_n(u)\) as \(u \to +\infty\)) recovers the iterated
large-field limits~\eqref{eq:polarized-limits}. At \(c = 0\),
\(J_n(0) = (n + 1)^{-1}\), yielding
\(R_2(0) \to K(\half - \tfrac{1}{3}) = K/6\),
\(R_4(0) \to 3K^2(\tfrac{1}{3} - \tfrac{2}{4} + \tfrac{1}{5}) = K^2/10\), and
hence the strictly positive zero-field fourth cumulant
\begin{equation}\label{eq:cumulant-eval}
  R_4(s, \beta, 0, n) - 3 R_2(s, \beta, 0, n)^2
    \to \frac{K^2}{10} - 3\left(\frac{K}{6}\right)^2 = \frac{K^2}{60} > 0,
\end{equation}
establishing~\eqref{eq:zero-cumulant}; dividing the fourth and squared second
limits gives the temperature- and stiffness-independent ratio
\(R_4(s, \beta, 0, n) / R_2(s, \beta, 0, n)^2 \to (K^2/10)/(K/6)^2 = 18/5\).

For Theorem~\ref{thm:field}(3), applying the same local reconnection transfer
along a further subsequence of finite trial batches simultaneously to the
magnetization density \(\mathcal M(w, b)\) and down-spin winding \(W_-(w, b)\)
reduces any bounded test \(g(\mathcal M)\ee^{\ii\theta W_-}\) (for continuous
\(g : \R \to \C\) and \(\theta \in \R\)) to conditionally independent
\(\mathrm{Bernoulli}(r)\) coloring of the captured arcs integrated over
\(r \sim \Unif(0, 1)\). For every \(r \in [0, 1]\) (including the endpoints
\(r = 0, 1\)), the arc magnetization concentrates in \(L^2\) around
\(\rho(\half - r)\), while Proposition~\ref{prop:physical-arcs} supplies the
arc-energy concentration and vanishing fourth arc sum needed for a conditional
binary-coloring central limit theorem yielding the Gaussian characteristic
function \(\ee^{-\theta^2 K r(1 - r)/2}\). Integrating over \(r \in [0, 1]\)
gives~\eqref{eq:spin-trans}; specializing to \(g(y) = \ee^{\ii\eta y}\) gives
joint characteristic-function convergence and hence weak convergence of
\((\mathcal M, W_-)\) to~\eqref{eq:joint-spin-limit}; and replacing \(g(y)\)
by \(\ee^{c y} g(y)\) and dividing by
\(\widetilde R_0(s, \beta, c, L) \to \ee^{\abs{c}\rho/2} J_0(\abs{c}\rho)\)
proves the tilted transform~\eqref{eq:tilted-trans}.

\section{Physical Discussion}\label{sec:discussion}

\subsection{Cycle-weight dependence under symmetry breaking}\label{subsec:m1-vs-m2}

Comparing the two-color Heisenberg ferromagnet (\(M = 2\)) established here
with the unweighted three-dimensional random-interchange process (\(M = 1\))
studied in~\cite{MisakiPD3} highlights how quantum spin degeneracy reshapes
macroscopic loop geometry. In both models, every nearest-neighbor swap moves
opposite labels across a bond, so the macroscopic windings obey a single global
zero-sum conservation law (\(\sum_i W_i = 0\)) and share the exact same
structural Gaussian bridge covariance \(K(\delta_{ij} P_i - P_i P_j)\) given
the normalized cycle partition \(P\) (note that the unweighted diffusivity
\(K_1 = \theta\kappa\) in~\cite{MisakiPD3} uses the unscaled time normalization
\(\E[\Phi_L] = L^{-1}\E[\sum_C W_C^2] \to K_1/2\), where \(\Phi_L\) itself
converges in distribution to a nondegenerate random variable of variance
\(7 K_1^2/24\), corresponding to
\(A_L^{(1)} = (\beta L)^{-1}\E[\sum_C W_C^2] \to K_1/(2\beta)\), whereas here
\(K = 4\rho_s\) is fixed by the spin-\(1/2\) Pauli twist; the two stiffness
constants are model-specific and are not claimed to be equal). Doubling the
cycle weight shifts the macroscopic partition law from \(\PD(1)\) to
\(\PD(2)\), changing the one-point intensity ratio to
\(\lambda_2(p)/\lambda_1(p) = 2(1 - p)\) (enhancing cycles of relative size
\(p < 1/2\) and suppressing cycles with \(p > 1/2\)) and raising the
dimensionless diagonal bridge factor
\(\E_{\PD(M)}[\sum_i P_i(1 - P_i)] = M / (1 + M)\) from \(1/2\) at \(M = 1\)
to \(2/3\) at \(M = 2\). Consequently, the zero-field winding energy obeys
\(A_L = \E_{L,s}[T(w)] \to \tfrac{2}{3} K = \tfrac{8}{3}\rho_s\) in the
spin-\(1/2\) Heisenberg ferromagnet, matching the rotational \(3/2\) factor
relating the zero-field winding estimator to the transverse spin
stiffness~\cite{FisherBarberJasnow1973,MisakiDyson,Sandvik1997} (see
also~\cite{PollockCeperley1987} for the superfluid path-integral winding
estimator and~\cite{BBBU2015} for numerical investigations of three-dimensional
loop models). Moreover,
Theorem~\ref{thm:squares} shows how conditioning on \(j\) cycles of prescribed
macroscopic fractions \(y_1, \dots, y_j\) shifts this all-cycle winding energy
to \(K\bigl(1 - \sum_{a=1}^j (y_a/\rho)^2 - (\rho - \sum_a y_a)^2/(3\rho^2)\bigr)\),
explicitly separating the selected cycles from the residual \(\PD(2)\)
background variance factor \(r^2/3\) while maintaining a uniform second-moment
bound across every even box size.

Equally striking is the macroscopic spin-winding observable of
Theorem~\ref{thm:field}. Because \(\mathrm{SU}(2)\) rotational symmetry makes
the macroscopic magnetization direction uniform on the sphere while the
total-spin radius concentrates around \(m(s)\)~\cite{OpenAI2026b,MisakiDyson},
the magnetization projection \(\mathcal M = \rho(\half - r)\) is governed at zero
external field by a uniform fraction \(r \sim \Unif(0, 1)\). Conditioned on
\(r\), the down-spin winding \(W_-\) is centered Gaussian with variance
\(K r(1 - r)\), so integrating over uniform \(r\) produces a non-Gaussian
mixture with temperature- and stiffness-independent fourth-to-second moment
ratio \(R_4 / R_2^2 \to 18/5\) (compared with \(3\) for a Gaussian), strictly
positive fourth cumulant \(\kappa_4 = K^2/60 > 0\), and dimensionless excess
kurtosis \(\kappa_4 / R_2^2 = 3/5\). Applying a scaled field \(h_L = c/V\)
weights the down-spin fraction density by \(\ee^{-c\rho r}\), and
color-reversal symmetry expresses the even winding moments purely through
\(u = \abs{c}\rho\). In the thermodynamic limit followed by \(u \to \infty\),
the fixed-field mixture implies that the rescaled winding \(\sqrt{u}\,W_-\)
converges in law to a symmetric Laplace distribution of variance \(K\), with
asymptotic moments \(R_2 \sim K / u\), \(R_4 \sim 6(K/u)^2\), and a monotonic
parameter-free crossover in \(R_4 / R_2^2\) from \(18/5\) to the Laplace
value \(6\). Measuring dimensionless
ratios of the crossover curves \eqref{eq:field-R2}--\eqref{eq:field-R4} (such
as \(\kappa_4/(3R_2^2)\)), the equal-length pair ratio
\(\E_{\mathrm{Palm}}[w_1^2 w_2^2] / (\Var_{\mathrm{Palm}}(w_1))^2 \to 1 + 2p^2/(1-p)^2\)
from~\eqref{eq:equal-pair-fourth}, or the conditioned all-cycle energy ratio
\(E_{K,\rho}(y)/(\tfrac{2}{3} K)\) from Theorem~\ref{thm:squares} in quantum
Monte Carlo simulations of the 3D Heisenberg ferromagnet provides direct
parameter-free tests (or, with independently measured \(K\) and \(\rho\),
quantitative tests) of the conditionally Gaussian \(\PD(2)\) winding bridge.
Ultracold-atom experiments have resolved magnon bound states and
spin-transport dynamics in one-dimensional Heisenberg
systems~\cite{Fukuhara2013,Jepsen2020}, providing experimental context for
studying exchange dynamics; a direct experimental measurement of the
three-dimensional equilibrium winding observables considered here remains an
open objective.

\subsection{Scope boundaries}\label{subsec:scope}

As summarized in Section~\ref{subsec:background}, the present paper stands
alongside two recent developments on three-dimensional random interchange:
Klippel~\cite{Klippel2026} (for unweighted \(M = 1\) in all dimensions
\(d \ge 3\)) and Peng and Wu~\cite{PengWu2027} (for \(M = 2\) along all
integer \(L\) and \(\mathrm{SU}(N)\) with \(N \ge 3\)). Beyond machine
verification in Lean~4.36.0, the core mathematical advances of the present
paper are the full spatial-winding bridge coupled to \(\PD(2)\) in
\(\ell^2 \times \ell^2\) with almost-sure zero total winding, the exact
integer-length local limit theorems with uniform Fourier--Laplace transforms
and Palm exponential moments, the local limit and uniform second-moment bound
for the all-cycle winding energy at prescribed integer lengths, the equivalence
of occurrence-weighted and history-first sampling together with complementary
\(\PD(2)\) partitions and conditionally Gaussian joined \((j+p)\)-cycle
winding bridges, arbitrary-order discrete lattice partial differences inside
the open length simplex, and the exact scaled-field spin-winding curves and
zero-field joint \((\mathcal M, W_-)\) law.

To keep the scope completely transparent, we highlight five explicit boundaries
of our theorems:
\begin{enumerate}
  \item \emph{Even side lengths:} all finite-volume limits run along even
  periodic simple cubic tori \(L = 2(n+2) \ge 4\) inherited from the upstream
  bipartite spin-stiffness core of~\cite{MisakiDyson}; odd side lengths are not
  covered here.
  \item \emph{Fixed low temperatures:} all results hold at fixed
  \(\beta, \tx > 0\) above an unspecified existential exchange-time threshold
  \(s = \beta \tx \ge s_* > 0\); critical behavior near the Curie temperature
  \(T_c\) and uniformity over temperature intervals lie outside scope.
  \item \emph{Single-axis winding:} spatial winding tracks the net integer
  seam crossing along one coordinate axis (rescaled by \((\beta L)^{-1/2}\));
  functional convergence of uniformly rooted three-dimensional cycle
  trajectories in \(C([0,1], \R^3)\) (established for unweighted \(M = 1\)
  in~\cite{MisakiPD3}, where the top cycles form increments of a single
  three-dimensional Brownian bridge) is not treated in the present work.
  \item \emph{All-cycle energy second moment and short-cycle tails:}
  Theorem~\ref{thm:squares}(2) establishes a uniform finite upper bound for
  \(V^j \E_{L,s}[N_k T^2]\) across every even box without stating a limiting
  value for \(V^j \E_{L,s}[N_k T^2]\). Combining Theorems~\ref{thm:joined}(3)
  and~\ref{thm:squares} already implies conditional \(L^1\) vanishing of the
  winding energy carried by cycles of length at most \(b_L = o(V)\), and
  combining the arbitrary-order Fourier decay of \(N_k M_4\) from
  Section~\ref{subsec:squares-proof} with Theorems~\ref{thm:hilbert}(3)
  and~\ref{thm:joined}(3) likewise yields uniform integrability of \(T^2\) and
  conditional \(L^2\) short-cycle vanishing; however, the present Lean
  formalization stops at the first-moment local limit and uniform
  second-moment upper bound of Theorem~\ref{thm:squares} and does not formalize
  those consequences as separate theorems.
  \item \emph{Two-color spin-\(1/2\) model:} higher cycle weights \(M \ge 3\)
  corresponding to \(\mathrm{SU}(M)\) quantum ferromagnets lie outside the
  scope of Theorems~\ref{thm:hilbert}--\ref{thm:squares}.
\end{enumerate}
Removing the even-parity restriction for the winding and exact-length local
refinements, lifting single-axis winding to full three-dimensional
Brownian-bridge trajectories for \(M = 2\), and extending the conditionally
Gaussian winding bridge to \(\mathrm{SU}(M)\) quantum interchange with
\(M \ge 3\) remain compelling open problems for future work.

\appendix
\section{Formal Verification in Lean~4}\label{app:verification}

Theorems~\ref{thm:hilbert}--\ref{thm:squares}, together with
Propositions~\ref{prop:second-response}--\ref{prop:rapid-angles} and
Lemmas~\ref{lem:projective-zero}--\ref{lem:fair-signs}, have been formally
verified in Lean~4.36.0 using Mathlib~v4.36.0~\cite{Lean4,Mathlib} (Lean commit
\code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}). The
standalone Apache-2.0 repository is maintained at
\url{https://github.com/takkyu2/heisenberg-pd2-winding-lean} (single-commit
snapshot \code{79a179263dcacc62b97b56ae07e6a65e2d4d8a30}; archived on Zenodo
at \url{https://doi.org/10.5281/zenodo.25963210}). No theorem from the
probability or mathematical-physics literature is assumed as an axiom, and no
floating-point calculation or external numerical certificate enters any proof.

\subsection{Sixteen dual-kernel comparison suites}\label{subsec:app-arch}

The standalone checkout comprises 4,971 files totaling 16,599,451~bytes
(15.83~MiB, well below the 500~MiB cap), including exactly 4,843 Lean~4.36.0
\code{module} files totaling 397,952 physical lines (longest file
\code{Dyson/Statement.lean} at 288 lines; 0 missing \code{module} headers,
0 unreachable \code{.lean} files, 0 \code{sorry} placeholders, and 0
\code{decide +kernel} calls in proof modules):
\begin{itemize}
  \item \code{SuMPD/**/*.lean} (4,026 modules: 3,372 general exchange, Fourier,
  and surgery modules inherited from the author's general-\(M\) interchange
  library plus 654 newly developed two-color modules under
  \code{SuMPD/TwoColor/} terminating at the two entry points
  \texttt{SuMPD/\allowbreak TwoColor/\allowbreak Conclusions.lean} and
  \texttt{SuMPD/\allowbreak TwoColor/\allowbreak SquareLaw.lean}; combined
  transitive source closure SHA-256 prefix \code{9d08f39c965e}, extending the
  3,976-file \code{Conclusions} sub-closure \code{b57ce7f4b25f}).
  \item \code{Dyson/**/*.lean} (817 upstream modules:
  \code{Dyson/Statement.lean}, \code{Dyson/Core.lean}, 808 modules under
  \code{Dyson/Core/}, and 7 modules under \code{Dyson/Agreement/}; transitive
  source closure SHA-256 prefix \code{1d00ed635812}), adapted from the
  Apache-2.0 companion repository \code{heisenberg-dyson-lean}~\cite{MisakiDyson}
  to supply the upstream order, concentration, ergodic-clock, and
  spin-stiffness inputs.
  \item \code{SuMPD/TwoColor/verification/} (54 standalone specification
  templates \code{H1*.lean.in}, 16 archived suite configs and summary logs,
  19 gzipped raw verification logs under \code{raw/}, frozen and combined build
  and axiom audit logs, and verification scripts \code{overlay.py},
  \code{check.py}, \code{check_squares.py}, \code{check_paper.py},
  \code{compare.sh}, and \code{receipts.py}).
\end{itemize}

All 4,843 proof modules are transitively reachable from
\code{SuMPD.TwoColor.Conclusions} and \code{SuMPD.TwoColor.SquareLaw}, and all
4,843 modules lie inside the union of the 16 dual-kernel comparison solution
closures. In the archived x86-64 Linux verification runs:
\begin{enumerate}
  \item \emph{Combined build and 2,800-declaration axiom audit:} building the
  two entry modules \texttt{SuMPD.\allowbreak TwoColor.\allowbreak Conclusions}
  and \texttt{SuMPD.\allowbreak TwoColor.\allowbreak SquareLaw} with
  \code{lake} \code{-f} \code{lakefile.h1.toml} \code{build} succeeded with
  linter warnings (27,935 Lake jobs, archived in
  \texttt{raw/\allowbreak H1-with-\allowbreak squares-build.log.gz}, extending
  the 27,835-job \code{Conclusions} build), and \texttt{\#print axioms} audited
  all 2,800 named theorems and lemmas across all 654 \code{SuMPD/TwoColor/}
  modules (2,790 depending on \code{Classical.choice}, \code{Quot.sound}, and
  \code{propext}; 5 on \code{Quot.sound} and \code{propext}; 5 on
  \code{propext} alone; 0 non-standard axioms).
  \item \emph{Sixteen dual-kernel comparisons (136 distinct targets):} each
  suite stages standalone challenge templates \code{H1*.lean.in} (the only files containing \code{sorry} placeholders,
  never imported by any proof module; 137 proof slots across 54 templates, each
  explicitly compared in at least one suite) inside an isolated replay
  workspace, checks \code{bubblewrap}~0.9.0 availability, and runs Lake
  Comparator with both Palomar's pinned \code{con-ron} (\code{--jobs=2}
  \code{--verified}, binary SHA-256 prefix \code{ef7244959fe5}) and
  Lean~4.36.0's default kernel, restricting \code{permitted_axioms} to
  \code{propext}, \code{Classical.choice}, and \code{Quot.sound}. The final
  archived run of every suite exited with status~0
  (\code{Your solution is okay!}), with \code{con-ron} accepting between 8,551
  and 111,661 exported declarations per suite and peak single-suite RSS
  2.02~GiB (Table~\ref{tab:suites}).
  \item \emph{Offline receipt and manifest integrity:} executing
  \code{python3 -B} on
  \texttt{SuMPD/\allowbreak TwoColor/\allowbreak verification/\allowbreak check\_paper.py}
  (invoking \code{check_squares.py} and \code{receipts.py}) verifies all 3
  pinned build files, both source closures (4,026 \code{SuMPD} and 817
  \code{Dyson} modules), the frozen and combined build and 2,800-declaration
  axiom logs, full 54-template / 137-slot coverage, and all 16 archived
  dual-kernel logs byte-for-byte without Lean, while
  \code{python3 -B scripts/check.py --manifest} enforces official Apache-2.0
  licensing, Palomar v0.4 metadata, reachability, hygiene, and the 4,967-file
  input manifest \texttt{docs/\allowbreak verification/\allowbreak sources.sha256}.
\end{enumerate}

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.08}
\setlength{\tabcolsep}{3.5pt}
\caption{Archived x86-64 Linux dual-kernel comparison suites under \texttt{SuMPD/\allowbreak TwoColor/\allowbreak verification/}. The 16 suites share foundational declarations (214 target entries covering 136 distinct targets and all 137 proof slots across 54 templates); the final archived run of all 16 suites passed both \code{con-ron --jobs=2 --verified} and Lean~4.36.0's default kernel with exit status~0.}
\label{tab:suites}
\begin{tabular}{@{}lllrrrr@{}}
\toprule
Suite & Challenge module & Solution module & Targets & \code{con-ron} decls & Wall time & Max RSS \\
\midrule
\code{fourth}     & \code{H1Fourth}            & \code{SuMPD.TwoColor.FourthTransfer}    & 12 &  83,741 &  4m 26s & 1,492 MiB \\
\code{ranked}     & \code{H1Ranked}            & \code{SuMPD.TwoColor.RankedWinding}     & 19 &  93,837 &  5m 29s & 1,766 MiB \\
\code{integer}    & \code{H1Integer}           & \code{SuMPD.TwoColor.EqualGrid}         &  6 & 109,528 & 51m 42s & 1,816 MiB \\
\code{local}      & \code{H1Local}             & \code{SuMPD.TwoColor.EqualFourth}       & 11 & 111,028 &  6m 49s & 2,045 MiB \\
\code{history}    & \code{H1History}           & \code{SuMPD.TwoColor.HistoryComplex}    & 13 & 111,146 &  7m 28s & 2,046 MiB \\
\code{spin}       & \code{H1SpinLaw}           & \code{SuMPD.TwoColor.SpinWeak}          &  9 &  91,276 &  5m 38s & 1,658 MiB \\
\code{difference} & \code{H1Difference}        & \code{SuMPD.TwoColor.IntegerDifference} &  1 & 109,646 &  6m 21s & 1,816 MiB \\
\code{tube}       & \code{H1MarkedDifferences} & \code{SuMPD.TwoColor.MarkedDifferences} &  3 & 111,249 &  7m 11s & 1,856 MiB \\
\code{quotient}   & \code{H1Conditional}       & \code{SuMPD.TwoColor.RatioDifferences}  &  4 & 111,389 &  7m 12s & 2,051 MiB \\
\code{hilbert}    & \code{H1Hilbert}           & \code{SuMPD.TwoColor.HilbertGrowth}     & 23 &  95,104 &  5m 47s & 1,787 MiB \\
\code{remainder}  & \code{H1Remainder}         & \code{SuMPD.TwoColor.RemainderTests}    & 18 & 111,448 &  6m 26s & 2,063 MiB \\
\code{joined}     & \code{H1Joined}            & \code{SuMPD.TwoColor.JoinedLaw}         & 21 & 111,661 &  6m 28s & 2,070 MiB \\
\code{squares}    & \code{H1Squares}           & \code{SuMPD.TwoColor.SquareLaw}         &  4 & 109,679 &  6m 19s & 1,816 MiB \\
\code{moments}    & \code{H1Moments}           & \code{SuMPD.TwoColor.HilbertGrowth}     & 29 &  68,118 &  3m 58s & 1,215 MiB \\
\code{trace}      & \code{H1Trace}             & \code{SuMPD.TwoColor.Conclusions}       & 39 &  94,139 &  5m 38s & 1,709 MiB \\
\code{colours}    & \code{H1Colours}           & \code{SuMPD.TwoColor.Colours}           &  2 &   8,551 &  0m 20s &   184 MiB \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Theorem concordance}\label{subsec:app-concordance}

Table~\ref{tab:concordance} maps every main theorem and key supporting
proposition in Sections~\ref{sec:model}--\ref{sec:spin-laws} to its verified
Lean declarations and implementing modules (under \code{SuMPD/TwoColor/}
unless qualified with \code{SuMPD/} or \code{Dyson/}).

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.08}
\setlength{\tabcolsep}{3.5pt}
\caption{Concordance between results in this paper and formally verified Lean~4.36.0 declarations in \code{heisenberg-pd2-winding-lean}. Unless prefixed by \code{SuMPD.} or \code{Dyson.}, declarations live in namespace \code{SuMPD.TwoColor} and proof modules live under \code{SuMPD/TwoColor/} (unless prefixed by \code{SuMPD/} or \code{Dyson/}). Every listed \code{SuMPD.TwoColor} and \code{SuMPD} declaration is verified directly in the 16 dual-kernel comparison suites of Table~\ref{tab:suites}; upstream declarations marked \(^\ddagger\) are compiled inside the 817-module \code{Dyson/} overlay and transitively checked in the dual-kernel comparator runs.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{5.65cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript result & Lean declaration & Proof module and suite \\
\midrule
Thm.~\ref{thm:hilbert}(1) & \code{ranked_winding}, \code{ranked_characteristic}, \code{ranked_covariance} & \code{RankedWinding.lean} (\code{ranked}) \\
Thm.~\ref{thm:hilbert}(2) & \code{low_hilbert}, \code{pd}\textsubscript{\code{2}}\code{_winding_zero} & \code{HilbertLaw.lean}, \code{WindingSum.lean} (\code{hilbert}) \\
Thm.~\ref{thm:hilbert}(3) & \code{low_hilbert_tests}, \code{low_decomposition}, \code{low_rank_tail}, \code{low_rank_response} & \code{HilbertGrowth.lean} (\code{hilbert}), \code{EnergyLimit.lean}, \code{TightRanks.lean}, \code{EvenResponse.lean} (\code{trace}) \\
Thm.~\ref{thm:local}(1) & \code{low_integer}, \code{low_equal_pair}, \code{SuMPD.count_equal_pair} & \code{IntegerGrid.lean}, \code{EqualGrid.lean}, \code{SuMPD/Count.lean} (\code{integer}) \\
Thm.~\ref{thm:local}(2) & \code{low_local_bridge}, \code{low_complex_local}, \code{low_palm_exponential} & \code{LocalBridge.lean}, \code{ComplexLocal.lean}, \code{PalmBound.lean} (\code{local}) \\
Thm.~\ref{thm:local}(3) & \code{low_palm_tests}, \code{low_mixed}, \code{LocalBridge.weak}, \code{bridge_fourth_pair}, \code{low_equal_pair}, \code{low_fourth_equal} & \code{LocalBridge.lean}, \code{MixedLocal.lean}, \code{BridgeFourth.lean}, \code{EqualGrid.lean} (\code{integer}), \code{EqualFourth.lean} (\code{local}) \\
Thm.~\ref{thm:joined}(1) & \code{labelFactor_product}, \code{tuples_product}, \code{presence_pos}, \code{low_extra}, \code{low_presence}, \code{low_history_tests}, \code{low_history_complex} & \code{Factorials.lean}, \code{RepeatSmall.lean}, \code{Presence.lean}, \code{HistoryTests.lean}, \code{HistoryComplex.lean} (\code{history}) \\
Thm.~\ref{thm:joined}(2) & \code{low_remainder}, \code{low_remainder_tests}, \code{chosen_total} & \code{RemainderLaw.lean}, \code{RemainderTests.lean}, \code{ChosenLaw.lean} (\code{remainder}) \\
Thm.~\ref{thm:joined}(3) & \code{joined_inside}, \code{joined_zero}, \code{joined_cov}, \code{low_joined} & \code{JoinInside.lean}, \code{JoinedLaw.lean} (\code{joined}) \\
Thm.~\ref{thm:diff}(1) & \code{low_differences}, \code{low_ratio_differences}, \code{low_moment_differences} & \code{IntegerDifference.lean} (\code{difference}), \code{RatioDifferences.lean}, \code{MomentDifferences.lean} (\code{quotient}) \\
Thm.~\ref{thm:diff}(2) & \code{complex_partial_derivative}, \code{low_marked_differences}, \code{conditional_partial_derivative}, \code{low_conditional_differences} & \code{ComplexDifference.lean}, \code{MarkedDifferences.lean} (\code{tube}), \code{ConditionalDifferences.lean} (\code{quotient}) \\
Thm.~\ref{thm:field}(1)--(2) & \code{raw_even}, \code{low_field_curve}, \code{low_cumulant}, \code{low_response} & \code{FieldSign.lean}, \code{FieldCurve.lean} (\code{spin}), \code{Fourth.lean} (\code{fourth}) \\
Thm.~\ref{thm:field}(3) & \code{low_spin_law}, \code{low_spin_transform}, \code{low_tilted_transform} & \code{SpinWeak.lean}, \code{SpinTransform.lean} (\code{spin}) \\
Thm.~\ref{thm:squares} & \code{low_squares} & \code{SquareLaw.lean} (\code{squares}) \\
\midrule
Sec.~\ref{subsec:upstream} (upstream inputs) & \code{zero_field}, \code{spin_inputs}, \code{Dyson.Agreement.order}\(^\ddagger\), \code{Dyson.Agreement.winding}\(^\ddagger\), \code{Dyson.Core.clocks}\(^\ddagger\), \code{Dyson.Core.bulk}\(^\ddagger\) & \code{SpinInputs.lean} (\code{fourth}, \code{trace}), \code{Dyson/Agreement/Order.lean}, \code{Dyson/Agreement/Winding.lean}, \code{Dyson/Core.lean} \\
Eq.~\eqref{eq:bridge-cov} (bridge cov.) & \code{cov_cross}, \code{cov_diag}, \code{cov_row}, \code{cov_form} & \code{Covariance.lean} (\code{fourth}) \\
Eqs.~\eqref{eq:fair-identities}--\eqref{eq:tilted-eighth} & \code{fair_winding}, \code{fixed_fourth}, \code{tilted_eighth}, \code{tilted_even}, \code{independent_square}, \code{independent_fourth} & \code{Colours.lean} (\code{fourth}, \code{colours}), \code{Thermal.lean} (\code{fourth}, \code{moments}) \\
Props.~\ref{prop:second-response}--\ref{prop:fourth-response} & \code{low_second}, \code{low_fourth}, \code{low_response} & \code{Second.lean}, \code{Fourth.lean} (\code{fourth}) \\
Prop.~\ref{prop:physical-arcs} & \code{physical_arcs} & \code{Clock.lean} (\code{fourth}) \\
Lem.~\ref{lem:projective-zero} & \code{normal_family}, \code{normal_limit}, \code{allNormal_measurable}, \code{winding_restrict}, \code{winding_product}, \code{pd}\textsubscript{\code{2}}\code{_winding_zero} & \code{WindingKernel.lean}, \code{WindingSecond.lean}, \code{WindingSum.lean} (\code{hilbert}, \code{moments}) \\
Lem.~\ref{lem:wind-exp}, Prop.~\ref{prop:rapid-angles} & \code{wind_exp}, \code{pairClock_exp}, \code{pairClock_square}, \code{low_rapid_angles} & \code{ExponentialArcs.lean}, \code{HilbertBound.lean}, \code{HilbertGrowth.lean} (\code{moments}), \code{TubeMode.lean} (\code{tube}) \\
Lem.~\ref{lem:fair-signs} & \code{sign_square}, \code{sign_fourth}, \code{signQuartic_range} & \code{SignTurn.lean}, \code{SignQuartic.lean} (\code{squares}) \\
\bottomrule
\end{tabularx}
\end{table}

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The archived x86-64 Linux logs and offline receipt checks represent local
self-assessed mechanical verification rather than external registry execution
or independent peer review. The natural-language exposition in
Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine
certification independent of the Lean proof terms.

\end{document}